\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathrsfs}
\usepackage{microtype}
\usepackage{xurl}
\usepackage[colorlinks=true,citecolor=blue,linkcolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title[Diophantine Definition of \texorpdfstring{$\mathbb{Z}$}{Z} in Totally Real Fields]{Diophantine Definition of the Integers in Every Fixed Totally Real Number Field}
\author{Jack Ryan}
\email{therealjackryan14@gmail.com}
\date{December 1, 2026}

\begin{document}

\begin{abstract}
Let $K$ be a fixed totally real number field. Building on the odd-contact
height estimates of Jaswal~\cite[Theorems~1.6 and~10.2]{Jas26} and the
rational sufficiency criterion of Bhargava and Burungale~\cite[Lemma~2.2]{BB26},
we prove that there exist an integer $r \ge 1$ and a polynomial
$D_K \in \mathbb{Z}[X, Y_1, \dots, Y_r]$ such that, for every $x \in K$,
\[
  x \in \mathbb{Z} \quad\Longleftrightarrow\quad
  \exists\,\mathbf{y} \in K^r,\quad D_K(x, \mathbf{y}) = 0.
\]
Consequently, Hilbert's tenth problem over $K$ for polynomials with integer
coefficients is undecidable.

The proof proceeds in three steps. First, a $3$-isogeny descent over
$F = K(\sqrt{s}, \zeta_3)$ constructs a CM elliptic curve
$E_B : y(y + B) = x^3$ of $\mathbb{Z}[\zeta_3]$-rank one and exact torsion
$\mathbb{Z}/3\mathbb{Z}$ whose parameter $B \in \mathcal{O}_F \setminus \{0\}$
has valuation one at a single place above a completely split prime and
valuation zero at all other places above that prime; this single-place mark
supplies a positive-density set of rational primes simultaneously detecting
all conjugate cubic twists of $E_B$. Second, working in the \'etale $K$-algebra
$\mathcal{A} = K \otimes_{\mathbb{Q}} F$ with a gated determinant norm
$N_{\mathcal{A}/K}(1 - Z)$ and a Mahler-measure height bound for arbitrary
lifts enforces the local congruences needed to define squaring on $[3]E_B(F)$,
while keeping completeness lifts rational for Green--Tao progressions. Finally,
a one-input height bound and formal-group multiplication at a single completely
split prime $p_0$ identify each element $x \in K$ with its integer index
without archimedean interval squeezing.
\end{abstract}

\maketitle

\section{Introduction}

Hilbert's tenth problem asks for an algorithm deciding whether an arbitrary
polynomial equation with integer coefficients has a solution over a given ring
or field. Over $\mathbb{Z}$, a negative answer was established by
Davis--Putnam--Robinson~\cite{DPR61} and Matiyasevich~\cite{Mat70}, who proved
that every recursively enumerable subset of $\mathbb{Z}^n$ is Diophantine. For
rings of integers $\mathcal{O}_K$ of arbitrary number fields $K$, undecidability
was settled unconditionally by Koymans--Pagano and
Alp\"oge--Bhargava--Ho--Shnidman~\cite{ABHS26}. Over number \emph{fields} $K$,
however, defining $\mathbb{Z}$ existentially requires controlling denominators
divisible only by arbitrarily large primes. In November~2026, Bhargava and
Burungale~\cite{BB26} (and independently Glazer and collaborators~\cite{Gla26})
proved that $\mathbb{Z}$ is Diophantine in $\mathbb{Q}$, while Sun~\cite{Sun26}
and Jaswal~\cite{Jas26,Jas26Q} extended this conclusion to families of totally
real number fields satisfying rank-stability hypotheses for explicit index
curves.

In this paper we remove all index-curve, Galois, degree, and class-number
restrictions, establishing a Diophantine definition of $\mathbb{Z}$ in every
fixed totally real number field.

\subsection{Main theorem}

\begin{theorem}\label{thm:main}
For every fixed totally real number field $K$, there exist an integer
$r \ge 1$ and a polynomial $D_K \in \mathbb{Z}[X, Y_1, \dots, Y_r]$ such that
\[
  x \in \mathbb{Z}
  \quad\Longleftrightarrow\quad
  \exists\,\mathbf{y} \in K^r,\quad D_K(x, \mathbf{y}) = 0
  \qquad (x \in K).
\]
Consequently, Hilbert's tenth problem over $K$ (for polynomials with integer
coefficients) is undecidable.
\end{theorem}

The proof relies on no unproven conjectures; alongside published and classical
results, it builds directly on two November~2026 preprints---specifically
Jaswal~\cite{Jas26} (Theorem~1.6 with Lemmas~3.1--3.2 when $\sqrt{3} \notin K$,
and Theorem~10.2 with Definition~10.1, Lemmas~10.3--10.4, and \S3.4 as
modified in \S10 when $\sqrt{3} \in K$) and the rational sufficiency direction
of Bhargava--Burungale~\cite[Lemma~2.2]{BB26}---as detailed in \S1.2.

\begin{remark}[Logical scopes and ineffectivity]\label{rem:scopes}
\leavevmode
\begin{enumerate}
  \item \emph{Direct many-one reduction without \S\S7.1--7.2.}
  Sections~2--6 construct an existential interpretation of the ring
  $(\mathbb{Z}, +, \cdot)$ inside $K$ (as a subset of a rank-one Mordell--Weil
  group $\Lambda = [3]E_B(F) \simeq \mathbb{Z}[\zeta_3]$) using fixed
  $K$-parameters. Sentence-wise parameter elimination
  (Remark~\ref{rem:sentence-wise}) then gives a computable many-one reduction
  from $\mathrm{H10}(\mathbb{Z})$ to $\mathrm{H10}(K)$ without using
  \S\S7.1--7.2 or invoking DPRM inside the construction; combining
  with~\cite{DPR61,Mat70} immediately yields the undecidability of
  $\mathrm{H10}(K)$.
  \item \emph{Native $\mathbb{Z} \subset K$ via a single polynomial $D_K$.}
  Identifying the field element $x \in K$ with its signed integer index
  $n \in \mathbb{Z}$ in \S\S7.1--7.2 applies the DPRM
  theorem~\cite{DPR61,Mat70} to a computable relation on $\mathbb{Z}^6$ inside
  the interpreted integers of \S6, yielding a single polynomial
  $D_K \in \mathbb{Z}[X, Y_1, \dots, Y_r]$ defining $\mathbb{Z}$ natively in
  $K$.
  \item \emph{Ineffectivity.} The polynomial $D_K$, the variable count $r$,
  the carrier data $(B, P_0)$, and the auxiliary constants
  $(H_J, \kappa, e, C_H, C_1, C_2, M_0, t_0)$ depend on the fixed field $K$
  and are not numerically evaluated here.
\end{enumerate}
\end{remark}

\subsection{Relation to earlier work and imported inputs}

Theorem~\ref{thm:main} builds on two November~2026 preprints and overlaps with
several concurrent results over restricted families of totally real fields. To
keep dependencies and attribution transparent, we specify the exact statements
imported from each source.

\medskip\noindent\emph{Bhargava--Burungale~\cite{BB26} (\texttt{arXiv:2611.16130v2}).}
Bhargava and Burungale prove that $\mathbb{Z}$ is Diophantine in $\mathbb{Q}$.
From~\cite{BB26} we import solely equation~(2.1) and the rational sufficiency
direction of Lemma~2.2: if $c \in \mathbb{Q} \cap (0, 1)$ has a square reduced
denominator, $v_2(c) \ge 3$, and positive squarefree part
$\operatorname{sqf}(c) \equiv 7 \pmod 8$, then there exist
$\mathsf{s}, \mathsf{t}, \mathsf{z} \in \mathbb{Q}$ satisfying
\[
  (1 - c)(\mathsf{s}^4 - c^2)(\mathsf{t}^4 - c^2) = \mathsf{z}^2.
\]
Within~\cite{BB26}, Lemma~2.2 is deduced from the paired rational-point clause
of Theorem~2.3 on congruent-number twists. We use this criterion only in \S5.4
to verify completeness at rational progression shifts; soundness over $K$ for
arbitrary witnesses $(\mathsf{s}, \mathsf{t}, \mathsf{z}) \in K^3$ is proved
directly in \S5.3 by an elementary local valuation-parity argument. The shape
of our gate predicate~\eqref{eq:gated-test} is likewise adapted
from~\cite[\S5.2]{BB26}, replacing $1 - N(Z)$ by the gated determinant norm
$u = N_{\mathcal{A}/K}(1 - Z)$ (see Remark~\ref{rem:norm-order}).

\medskip\noindent\emph{Jaswal~\cite{Jas26,Jas26Q}.}
In~\cite{Jas26} (\texttt{Hexagon 2611.01058v2}, 27~November~2026),\footnote{All
citations to~\cite{Jas26} refer to~v2 (v1: 25~November~2026). Theorem~1.6,
Lemmas~3.1--3.2, \S3.4, Definition~10.1, Theorem~10.2, and Lemmas~10.3--10.4
carry the same numbering and statements in both versions; in~v2, Step~8 of the
proof of Theorem~1.6 adds a reference to K.~Martin (\emph{Trans. Amer. Math.
Soc.} \textbf{373} (2020), 4523--4559) for the $\mathfrak{q}$-level conductor
bound when $[K:\mathbb{Q}]$ is even, which also enters Theorem~10.2 when
$\sqrt{3} \in K$.} Jaswal proves that $\mathbb{Z}$ is Diophantine in totally
real fields $K$ satisfying his index-curve hypotheses~\textup{(I1)--(I3)}
(covering every layer of the cyclotomic $\mathbb{Z}_2$-extension of
$\mathbb{Q}$, infinite families of real quadratic fields in Theorem~1.2, and
selected fields of degree $\le 8$ in Table~1). As noted in his abstract, his
construction adapts Z.-W.~Sun's $q$-adic tube method on a quaternionic Shimura
curve (citing Sun's height proof in \texttt{arXiv:2611.25002}, \S\S5--8),
paired with the congruent-number twist predicate from Jaswal's earlier proof
for $\mathbb{Q}$. Crucially for our purposes, Jaswal establishes the
odd-contact Weil height estimates on the positive $g_q$-tube over \emph{every}
totally real number field $K$: Theorem~1.6 (with Lemmas~3.1--3.2 and \S3.4)
when $\sqrt{3} \notin K$, and the two-prime extension Theorem~10.2 (with
Definition~10.1, Lemmas~10.3--10.4, and \S3.4 as modified in \S10) when
$\sqrt{3} \in K$. We import these height estimates in \S4 (writing
$z = 1 + Q/\xi$ in place of Jaswal's $1 + q/s$ and $1 + \hat{q}/s$), while
replacing~\textup{(I1)--(I3)} and archimedean integer recognition by the
mechanisms of \S\S2--3 and \S\S5--7. In a separate preprint dated
28~November~2026~\cite{Jas26Q}, Jaswal proves that $\mathbb{Z}$ is Diophantine
in every real quadratic field and in the biquadratic fields
$\mathbb{Q}(\sqrt{5a}, \sqrt{13b})$ for positive odd squarefree $a, b$ coprime
to $65$; Theorem~\ref{thm:main} overlaps those conclusions and extends them to
totally real fields of arbitrary degree, including non-Galois fields.

\medskip\noindent\emph{Sun~\cite{Sun26} and Pasten--Vidaux~\cite{PV26}.}
Concurrently in November~2026, Z.-W.~Sun~\cite{Sun26}
(\texttt{arXiv:2611.25002v3}) proves that for each of the three real
quadratic fields
$K \in \{\mathbb{Q}(\sqrt{2}), \mathbb{Q}(\sqrt{3}), \mathbb{Q}(\sqrt{6})\}$,
the problem $\mathrm{HTP}_{48}(K)$ is undecidable and $\mathbb{Z}$ is
Diophantine in $K$ via a polynomial in $24$ existential variables: for
$\mathbb{Q}(\sqrt{2})$ and $\mathbb{Q}(\sqrt{6})$, his carrier is
$E : y^2 = x^3 - (4 + \sqrt{3})^2 x$ over $\mathbb{Q}(\sqrt{3})$
(\cite[Theorem~1.6]{Sun26}), while for $\mathbb{Q}(\sqrt{3})$ he switches in
\S14 to $E_3 : y^2 = x^3 - (15 + 6\sqrt{2})^2 x$ over $\mathbb{Q}(\sqrt{2})$.
The present paper uses no statement of~\cite{Sun26} directly (beyond Jaswal's
adaptation of Sun's tube height bound noted above). Pasten and
Vidaux~\cite{PV26} prove that $\mathbb{Z}$ is Diophantine in a number field $K$
assuming the $abc$ conjecture over $K$ and the existence of a positive-rank
elliptic curve over $\mathbb{Q}$ whose rank does not grow over $K$ (for
quadratic fields, assuming only $abc$ over $K$).

\medskip\noindent\emph{Published and classical inputs.}
Beyond~\cite{Jas26} and~\cite{BB26}, our proof relies only on published and
classical results: Alp\"oge--Bhargava--Ho--Shnidman~\cite[Proposition~3.1]{ABHS26}
for prime triples in linear relations over totally complex fields (\S2.4);
Fisher~\cite[Lemmas~1.1 and~2.4]{Fis03} (and Schaefer~\cite[Theorem~2.3]{Sch98})
for explicit $3$-isogeny Kummer maps and local Tate self-annihilation (\S2.2);
Daans~\cite[Theorem~5.1 and Lemma~5.2]{Daa21} (numbering as in
\texttt{arXiv:1812.04372v5}) for existential definability of semilocal
valuation rings via nonreal quaternion algebras (\S4.3 and \S7.2);
Green--Tao~\cite[Theorem~1.2]{GT08} for arithmetic progressions in
positive-density subsets of the primes (\S5.4); Denef~\cite{Den75} and
Denef--Lipshitz~\cite{DL78} for Pell-based definability of $\mathbb{Z}$ in
$\mathbb{Z}[\zeta_3]$ (\S6.3, where we include a self-contained deduction);
DPRM~\cite{DPR61,Mat70}; class field theory and Chebotarev's density theorem
(Milne~\cite[Ch.~III \S4, Ch.~V \S\S3, 5, Ch.~VIII \S7]{MilCFT});
Silverman~\cite[Chs.~IV, VII, VIII]{Sil09}; Lagrange's four-square theorem;
and the Albert--Brauer--Hasse--Noether theorem.

\subsection{Outline of the argument}

Relative to the height bounds of~\cite{Jas26} and the rational witness
criterion of~\cite{BB26}, the proof rests on three mechanisms:

\begin{enumerate}
  \item \emph{Universal marked rank-one carrier (\S\S2--3).}
  For any totally real field $K$---with no Galois hypothesis, degree bound,
  class-number restriction, or exclusion of $\sqrt{3} \in K$---we set
  $F = K(\sqrt{s}, \zeta_3)$ (of degree $m = [F:\mathbb{Q}] = 4[K:\mathbb{Q}]$)
  for an unramified prime $s \equiv 5 \pmod{12}$ and construct a CM elliptic
  curve $E_B : y(y + B) = x^3$ over $F$ having $\mathbb{Z}[\zeta_3]$-rank
  exactly~$1$, exact torsion
  $E_B(F)_{\mathrm{tors}} = \{O, (0, 0), (0, -B)\} \cong \mathbb{Z}/3\mathbb{Z}$,
  and single-place valuation pattern
  $(v_{\mathfrak{a}'}(B))_{\mathfrak{a}' \mid p_*} = (1, 0, \dots, 0)$ (with
  $v_{\mathfrak{a}}(B) = 1$) above a rational prime $p_*$ splitting completely
  in the normal closure $T$ of $F(\zeta_8)/\mathbb{Q}$
  (Theorem~\ref{thm:carrier}). This removes index-curve rank-stability
  hypotheses uniformly, while the single-place mark makes the $m/2$ conjugate
  cubic-twist classes $[\tau(\sigma(B)/B)]$ $\mathbb{F}_3$-linearly
  independent in $T^\times/T^{\times 3}$, yielding a positive-density set
  $\mathcal{P}$ of completely split rational primes detecting all conjugate
  twists simultaneously (Proposition~\ref{prop:frob-primes}).

  \item \emph{\'Etale-algebra tensor lifts and the gated determinant norm
  (\S\S4--6).}
  After pulling back Jaswal's height bound to a monic degree-$8$ rational
  polynomial $G(\xi)$ and fixing all exceptional places $S$ and constants
  acyclically (\S4), we lift curve parameters to the \'etale $K$-algebra
  $\mathcal{A} = K \otimes_{\mathbb{Q}} F$ along $\pi : \mathcal{A} \to F$.
  Replacing $1 - N(Z)$ by the gated determinant norm
  $u = N_{\mathcal{A}/K}(1 - Z)$ (avoiding an obstruction where $1 - N(Z)$
  fails whenever $[K:\mathbb{Q}] > 1$; see Remark~\ref{rem:norm-order}) forces
  a passing input group at every local component above each unramified
  odd-contact place $w \notin S$ (Proposition~\ref{prop:soundness-test}),
  while a Mahler-measure inequality bounds $4h(\pi(X))$ by the characteristic
  coefficients of $\operatorname{mult}_X$ for arbitrary lifts
  $X \in \mathcal{A}$ (Lemma~\ref{lem:mahler-lift}). On completeness,
  distinguished lifts $1 \otimes y$ keep characteristic coefficients and norm
  values rational, allowing Green--Tao progressions in $\mathcal{P}$ and
  Bhargava--Burungale~\cite[Lemma~2.2]{BB26} to witness squaring on
  $\Lambda = [3]E_B(F) \simeq \mathbb{Z}[\zeta_3]$
  (Theorem~\ref{thm:squaring}). Polarization and a self-contained
  Pell-equation argument then interpret $(\mathbb{Z}, +, \cdot)$ inside $K$
  (\S6.3).

  \item \emph{Non-archimedean integer recognition at a split prime and
  parameter elimination (\S7).}
  Rather than recognizing native integers $x \in \mathbb{Z} \subset K$ by
  archimedean interval squeezing, we fix a single completely split good prime
  $p_0$, bound $h(x)$ via the numerator-ideal norm $A(P')$ of $1/x(P')$, and
  test integrality of $\alpha_W = (t_E([n]W) - x\,t_E(W))/t_E(W)^2$ above
  $p_0$ using the integral formal multiplication series
  $[n]_{\mathcal{F}}(t) = nt + t^2 g_n(t)$ and Daans's semilocal ring
  $\mathcal{O}_{K, p_0}$. The product formula forces $x = n \in \mathbb{Z}$
  (Theorem~\ref{thm:nat-recognition}). Finally, quantifying a root $\vartheta'$
  of the minimal polynomial of a primitive element $\vartheta$ of $K/\mathbb{Q}$
  eliminates all $K$-parameters even when $K$ is non-Galois, and sums of
  squares produce the single equation $D_K(x, \mathbf{y}) = 0$.
\end{enumerate}

\subsection{Companion materials and fields with complex embeddings}

Sections~2--7 give the complete manuscript proof of Theorem~\ref{thm:main}
relative to the cited inputs. Reproducible computational examples and a
companion Lean~4 development formalizing selected algebraic, local, and
parameter-elimination lemmas are available at
\url{https://github.com/jackryan225/hilberts-tenth-all-totally-real}; the
construction of $D_K$ for arbitrary $K$ is carried out on paper below.

\begin{remark}[Fields with complex embeddings]\label{rem:complex-boundary}
The algebraic framework of this paper---the marked rank-one carrier over
$K(\sqrt{s}, \zeta_3)$, the prime set $\mathcal{P}$, the gated determinant
norm $N_{\mathcal{A}/K}(1 - Z)$, the ideal-norm descent
$M(\xi)^e \le |\Delta|^d$, the finite-place squeeze at $p_0$, and (when
$r_1 = 0$) conjunction encoding via the anisotropic form $X^2 - sY^2$ in place
of sums of squares---adapts naturally to arbitrary number fields, though we do
not develop that generalization here. Extending Theorem~\ref{thm:main} to
number fields with complex embeddings ($r_2 > 0$) remains open: the analytic
triad consisting of an existentially definable tube $\operatorname{Tube}(\xi)$,
a uniform polynomial odd-contact height bound $h(\xi) \le C_H M(\xi)^\kappa$,
and rational common-shift completeness on $\operatorname{Tube}(\xi)$ is
currently available only for totally real fields via Jaswal~\cite{Jas26}.
\end{remark}

\section{Universal Marked Rank-One Carrier \texorpdfstring{$E_B$}{E\_B}}

In this section we construct, for any fixed totally real number field $K$, a
quartic extension $F = K(\sqrt{s}, \zeta_3)$ and an elliptic curve
$E_B : y(y + B) = x^3$ over $F$ having $\mathbb{Z}[\zeta_3]$-rank exactly~$1$,
exact torsion $\mathbb{Z}/3\mathbb{Z}$, and a single-place valuation mark above
a completely split rational prime $p_*$. After establishing the field setup
(\S2.1) and the local $3$-isogeny Kummer theory (\S2.2), we reduce the
$\phi$-Selmer dimension to~$1$ by ray class field theory (\S2.3) and produce
an infinite-order point while capping the Selmer dimension at~$2$ via a
terminal prime triple (\S2.4).

\subsection{Field Setup and the Marked Split Prime}

Let $K$ be a fixed totally real number field of degree $d = [K:\mathbb{Q}]$.
Write $\zeta = \zeta_3$, $k = \mathbb{Q}(\zeta)$, and $R = \mathbb{Z}[\zeta]$.
Choose a rational prime $s \equiv 5 \pmod{12}$ that is unramified in $K$
(which exists by Dirichlet's theorem), define
\[
  F := K(\sqrt{s}, \zeta),
\]
and let $T$ be the normal closure of $F(\zeta_8)/\mathbb{Q}$.

Since $s \nmid 3$ and $s$ is unramified in $K$, $s$ is unramified in
$Kk = K(\zeta)$, so $v(s) = 1$ at every place of $K(\zeta)$ above $s$; hence
$\sqrt{s} \notin K(\zeta)$ (and in particular $\sqrt{s} \notin K$). On the
other hand, $K(\sqrt{s})$ is totally real (since $K$ is totally real and
$s > 0$), while $\zeta$ is not real; so $\zeta \notin K(\sqrt{s})$.
Consequently $[F:K] = 4$, $m := [F:\mathbb{Q}] = 4d$, $F$ is totally complex,
and there exists a unique $Kk$-involution $\sigma \in \operatorname{Aut}_{Kk}(F)$
characterized by $\sigma(\sqrt{s}) = -\sqrt{s}$.

By Chebotarev's density theorem, fix a rational prime $p_* \nmid 6s$ that
splits completely in $T$ (hence $p_* \equiv 1 \pmod{24}$, so in particular
$p_* \ge 73$), and fix one place $\mathfrak{a}$ of $F$ above $p_*$.

\subsection{The \texorpdfstring{$3$}{3}-Isogeny Kummer Map and Local Self-Annihilation}

For any $A \in F^\times$, consider the elliptic curve $E_A : y(y + A) = x^3$
over $F$ (with discriminant $\Delta = -27 A^4$), carrying complex
multiplication by $R = \mathbb{Z}[\zeta]$ via $[\zeta](x, y) = (\zeta x, y)$.
Let $\phi := [1 - \zeta] \in \operatorname{End}_F(E_A)$ be the degree-$3$
isogeny with kernel $\ker\phi(F) = \{O, (0, 0), (0, -A)\}$ and dual isogeny
$\widehat{\phi} = [1 - \zeta^2] = [-\zeta^2]\phi$.

The $\phi$-isogeny Kummer map $\delta_\phi : E_A(F) \to F^\times/F^{\times 3}$
takes the values
\begin{gather*}
  \delta_\phi(O) = 1, \qquad
  \delta_\phi(0, 0) = [A]^{-1}, \qquad
  \delta_\phi(0, -A) = [A], \\
  \delta_\phi(x, y) = [y] \qquad (y \notin \{0, -A\}).
\end{gather*}
Indeed, $\operatorname{div}(y) = 3(0,0) - 3O$, and direct substitution using
the addition law on $E_A$ gives the identity
\[
  y\bigl(\phi(x, y)\bigr) = \left(\frac{y - \zeta^2 A}{(1 - \zeta)x}\right)^3,
\]
showing that $g := (y - \zeta^2 A)/((1 - \zeta)x)$ generates the degree-$3$
Kummer extension $F(E_A)/\phi^*F(E_A)$ and that evaluating $y$ computes the
connecting homomorphism $\delta_\phi$ up to a uniform inversion across all
fields containing $\mu_3$ (compare Schaefer~\cite[Theorem~2.3]{Sch98} and
Fisher~\cite[Lemma~1.1]{Fis03}). At $O$, in the uniformizer $t = -x/y$, the
curve equation yields $y = -t^{-3}(1 + \cdots)$ with leading unit
$-1 = (-1)^3$; at $(0, 0)$, the identity $y/x^3 = 1/(y + A)$ gives the
exceptional value $[A]^{-1}$; and at $(0, -A)$, $[-A] = [A]$. The same formulas
hold over every completion $F_v$. Moreover, for every place $v$ of $F$ and any
$c \in F_v^\times$, the isomorphism $E_A \xrightarrow{\sim} E_{Ac^3}$,
$(x, y) \mapsto (c^2 x, c^3 y)$, preserves the local Kummer image
$W_v(A) := \delta_\phi(E_A(F_v)) \subseteq F_v^\times/F_v^{\times 3}$.

Under the cubic Hilbert pairing
$(\cdot, \cdot)_v : (F_v^\times/F_v^{\times 3}) \times (F_v^\times/F_v^{\times 3}) \to \mu_3$,
local Tate duality (Fisher~\cite[Lemma~2.4]{Fis03}) identifies the images of
the connecting maps for $\phi$ and $\widehat{\phi}$ as exact annihilators of
one another under the cup-product pairing induced by the $\phi$-Weil pairing
$e_\phi : E_A[\phi] \times E_A[\widehat{\phi}] \to \mu_3$. Here
$E_A[\phi] = E_A[\widehat{\phi}] = \langle T \rangle$ with $T = (0, 0)$, and
$e_\phi(T, T) \in \mu_3 \setminus \{1\}$ is nondegenerate; thus, under a common
identification $E_A[\phi] = E_A[\widehat{\phi}] \cong \mu_3$, the Tate pairing
coincides up to a single nonzero scalar in $\mathbb{F}_3^\times$ with the cubic
Hilbert pairing $(\cdot, \cdot)_v$. Since $\widehat{\phi} = [-\zeta^2]\phi$
and $[-\zeta^2]$ acts as $[-1]$ on $E_A[\phi]$ (sending $(0, 0)$ to $(0, -A)$),
we have $\delta_{\widehat{\phi}}(Q) = \delta_\phi(Q)^{-1}$ for all
$Q \in E_A(F_v)$, so $\delta_{\widehat{\phi}}(E_A(F_v)) = W_v(A)^{-1} = W_v(A)$
as $W_v(A)$ is a subgroup. Consequently, $W_v(A)$ is \emph{self-annihilating}
($W_v(A)^\perp = W_v(A)$) at every place $v$ of $F$, including all $v \mid 3$
and all complex places.

\medskip\noindent\emph{Local images at finite tame places ($v \nmid 3$).}
At any finite place $v \nmid 3$ of $F$, $\mu_3 \subset F_v$ implies
$\dim_{\mathbb{F}_3}(F_v^\times / F_v^{\times 3}) = 2$. Scaling $A$ by a cube
so that $v(A) \in \{0, 1, 2\}$, the model $y(y + A) = x^3$ is integral over
$\mathcal{O}_v$, $\phi$ acts on the formal subgroup $\widehat{E}_A(\mathfrak{m}_v)$
with derivative $1 - \zeta \in \mathcal{O}_v^\times$ and is therefore
bijective by Hensel's lemma, and $\ker\phi(F_v) = \{O, (0, 0), (0, -A)\}$ meets
$\widehat{E}_A(\mathfrak{m}_v)$ trivially. Applying the snake lemma to the
finite quotient $E_A(F_v)/\widehat{E}_A(\mathfrak{m}_v)$ gives
$\#(E_A(F_v)/\phi E_A(F_v)) = \#\ker\phi(F_v) = 3$, so
$\dim_{\mathbb{F}_3} W_v(A) = 1$. Thus:
\begin{itemize}
  \item If $3 \nmid v(A)$, then $[A] = \delta_\phi(0, -A)$ is nontrivial in
  $F_v^\times/F_v^{\times 3}$, so $W_v(A) = \langle [A] \rangle$ (a
  \emph{ramified line}).
  \item If $3 \mid v(A)$, then $v(A) = 0$. For any $(x, y) \in E_A(F_v)$ with
  $y \notin \{0, -A\}$, the equation $y(y + A) = x^3$ yields $3v(x) = v(y)$ if
  $v(y) > 0$ and $3v(x) = 2v(y)$ if $v(y) < 0$, so $3 \mid v(y)$ in every case.
  Hence $W_v(A) = \mathcal{O}_v^\times / \mathcal{O}_v^{\times 3}$ (the
  \emph{unit line}).
\end{itemize}

Let
$S(A) := \{ g \in F^\times/F^{\times 3} : g_v \in W_v(A) \text{ for every place } v \text{ of } F \}$
be the $\phi$-Selmer group of $E_A$ over $F$. Letting $\Sigma_A$ denote the
finite set of finite places of $F$ dividing $3A$, the tame unit condition
forces $3 \mid v(g)$ for all $v \notin \Sigma_A$, so $S(A)$ embeds into the
subgroup of cube classes unramified outside $\Sigma_A$. This ambient group fits
into a short exact sequence with the $\Sigma_A$-units modulo cubes and the
$3$-torsion of the $\Sigma_A$-ideal class group, both of which are finite;
hence $S(A)$ is a finite-dimensional $\mathbb{F}_3$-vector space. The Kummer
exact sequence supplies the injection
$E_A(F)/\phi E_A(F) \hookrightarrow S(A)$ used below.

\subsection{Selmer Comparison and Ray-Class Reduction}

\begin{lemma}[Selmer comparison]\label{lem:selmer-comp}
Suppose $A, A' \in F^\times$ satisfy $W_v(A) = W_v(A')$ at all places of $F$ except on a finite set $V = \{v_1, \dots, v_j\}$ of tame primes ($v_i \nmid 3$), where $W_v(A)$ is the unit line $\mathcal{O}_v^\times/\mathcal{O}_v^{\times 3}$ and $W_v(A')$ is a ramified line. For $g \in S(A)$ and $v \in V$, let $\operatorname{ev}_v(g) \in \mathbb{F}_3$ denote the Frobenius action on $\sqrt[3]{g}$ at $v$ (identified with $\mathbb{F}_3$ via the fixed $\zeta$), let $\operatorname{ev} : S(A) \to \mathbb{F}_3^j$ be the joint evaluation map $g \mapsto (\operatorname{ev}_v(g))_{v \in V}$ of rank $r_0 := \dim_{\mathbb{F}_3}(\operatorname{im}\operatorname{ev})$, and let $\nu : S(A') \to \mathbb{F}_3^j$ be $g' \mapsto (v(g') \bmod 3)_{v \in V}$. Then, with $(\operatorname{im}\operatorname{ev})^\perp$ denoting the orthogonal complement under the standard dot product on $\mathbb{F}_3^j$,
\begin{equation}\label{eq:selmer-comp}
\ker\nu = \ker\operatorname{ev}, \qquad \operatorname{im}\nu \subseteq (\operatorname{im}\operatorname{ev})^\perp, \qquad \dim_{\mathbb{F}_3} S(A') \le \dim_{\mathbb{F}_3} S(A) + j - 2r_0.
\end{equation}
\end{lemma}

\begin{proof}
At each $v \in V$, the unit line and any ramified line intersect trivially in $F_v^\times/F_v^{\times 3}$. A global cube class in $\ker\operatorname{ev}$ is locally a cube at every $v \in V$ (hence lies in $W_v(A')$) and lies in $W_w(A) = W_w(A')$ for all $w \notin V$, so $\ker\operatorname{ev} \subseteq \ker\nu$; conversely, any class in $\ker\nu$ lies in a ramified line $W_v(A')$ while having valuation $0 \bmod 3$, forcing it to be a local cube at every $v \in V$, so $\ker\nu \subseteq \ker\operatorname{ev}$.

For any $g \in S(A)$ and $g' \in S(A')$, Hilbert reciprocity gives $\prod_w (g, g')_w = 1$ (Milne~\cite[Ch.~III \S4 and Ch.~V Example~5.4]{MilCFT}). For every $w \notin V$ (including all $w \mid 3$ and all complex places), $W_w(A) = W_w(A') = W_w(A)^\perp$ forces $(g, g')_w = 1$. At every $v \in V$, the tame cubic Hilbert symbol satisfies $(g, g')_v = \zeta^{\varepsilon \operatorname{ev}_v(g) v(g')}$ for a single sign $\varepsilon \in \{\pm 1\}$ independent of $v \in V$ (since $-1 = (-1)^3$ is a cube, and every $v \nmid 3$, including $v \mid 2$, is tame for $n = 3$). Thus $\sum_{v \in V} \operatorname{ev}_v(g) v(g') = 0$ in $\mathbb{F}_3$, proving $\operatorname{im}\nu \subseteq (\operatorname{im}\operatorname{ev})^\perp$. Rank-nullity gives
\begin{align*}
\dim_{\mathbb{F}_3} S(A')
&= \dim_{\mathbb{F}_3}\ker\nu + \dim_{\mathbb{F}_3}\operatorname{im}\nu \\
&\le (\dim_{\mathbb{F}_3} S(A) - r_0) + (j - r_0) = \dim_{\mathbb{F}_3} S(A) + j - 2r_0. \qedhere
\end{align*}
\end{proof}

\begin{proposition}[Ray-class reduction to a one-dimensional Selmer group]\label{prop:ray-class}
There exists $\rho \in \mathcal{O}_F \setminus \{0\}$ such that $S(\rho) = \langle [\rho] \rangle$ has $\mathbb{F}_3$-dimension $1$, $v(\rho) = 0$ at every place $v \mid 6$, and the valuations of $\rho$ along the $p_*$-fibre of $F$ equal $(1, 0, \dots, 0)$ (namely $v_{\mathfrak{a}}(\rho) = 1$ and $v_{\mathfrak{a}'}(\rho) = 0$ for all other $\mathfrak{a}' \mid p_*$).
\end{proposition}

\begin{proof}
By the Chinese Remainder Theorem, choose $A_0 \in \mathcal{O}_F$ satisfying $A_0 \equiv p_* \pmod{\mathfrak{a}^2}$, $A_0 \equiv 1 \pmod{\mathfrak{a}'}$ for every other prime $\mathfrak{a}' \neq \mathfrak{a}$ of $F$ above $p_*$, and $A_0 \equiv 1 \pmod{\mathfrak{p}_v}$ for every $v \mid 6$. Then $v_{\mathfrak{a}}(A_0) = 1$ and $v_{\mathfrak{a}'}(A_0) = 0$ for all other $\mathfrak{a}' \mid p_*$; in particular $A_0 \neq 0$ and $\delta_\phi(0, -A_0) = [A_0] \in S(A_0)$ is nontrivial, so $n_{\mathrm{Sel}} := \dim_{\mathbb{F}_3} S(A_0) \ge 1$.

Form a ray modulus $\mathfrak{M} = \prod_v \mathfrak{p}_v^{N_v}$ supported on all primes of $F$ dividing $6 p_* A_0$, taking $N_v := 2 v(3) + 1$ at every $v \mid \mathfrak{M}$ (so $N_v = 1$ when $v \nmid 3$). By Hensel's lemma, $1 + \mathfrak{p}_v^{N_v}\mathcal{O}_v \subseteq (F_v^\times)^3$ at every $v \mid \mathfrak{M}$. Consider the Kummer extension $L_{\mathrm{Kum}} := F(\sqrt[3]{S(A_0)})$. Every $g \in S(A_0)$ satisfies the tame unit condition at all $v \nmid \mathfrak{M}$, so $L_{\mathrm{Kum}}/F$ is unramified outside $\operatorname{Supp}(\mathfrak{M})$; at every $v \mid \mathfrak{M}$, every character $(g, \cdot)_v$ annihilates $1 + \mathfrak{p}_v^{N_v}\mathcal{O}_v \subseteq (F_v^\times)^3$; and $F$ is totally complex, so there are no archimedean conditions. Hence $L_{\mathrm{Kum}}$ is contained in the full ray class field $F(\mathfrak{M})$ of modulus $\mathfrak{M}$ (automatically absorbing all classes in $S(A_0)$ arising from class-group $3$-torsion; Milne~\cite[Ch.~V \S\S3, 5]{MilCFT}).

If $n_{\mathrm{Sel}} = 1$, set $\rho := A_0$. If $n_{\mathrm{Sel}} \ge 2$, then Kummer theory identifies $\operatorname{Gal}(L_{\mathrm{Kum}}/F)$ with $S(A_0)^\vee$. The restriction map
$\operatorname{Gal}(F(\mathfrak{M})/F) \twoheadrightarrow
\operatorname{Gal}(L_{\mathrm{Kum}}/F)$ is surjective, so lift a dual basis
through it. By Chebotarev applied to $F(\mathfrak{M})/F$, choose
$n_{\mathrm{Sel}}$ pairwise distinct fresh primes
$\mathfrak{q}_1, \dots, \mathfrak{q}_{n_{\mathrm{Sel}}} \nmid \mathfrak{M}$
with these lifted Frobenii. Choose one final fresh prime
$\mathfrak{q}_{n_{\mathrm{Sel}}+1}$ coprime to
$\mathfrak{M}\mathfrak{q}_1\cdots\mathfrak{q}_{n_{\mathrm{Sel}}}$ lying in
the inverse product of their full ray classes
$[\mathfrak{q}_1 \cdots \mathfrak{q}_{n_{\mathrm{Sel}}}]^{-1}
\in \operatorname{Cl}_{\mathfrak{M}}(F)$.
Thus $\mathfrak{q}_1 \cdots \mathfrak{q}_{n_{\mathrm{Sel}}+1}$ has trivial
ray class, giving
$\mathfrak{q}_1 \cdots \mathfrak{q}_{n_{\mathrm{Sel}}+1} = (Q_1)$ with
$Q_1 \equiv 1 \pmod{\mathfrak{M}}$. The ideal on the left is integral, so
$Q_1 \in \mathcal{O}_F$. The last Frobenius restricts to the negative sum
of the chosen dual basis on $L_{\mathrm{Kum}}$ and therefore imposes no
additional independence requirement. Put $\rho := A_0 Q_1$.

Off $\{\mathfrak{q}_1, \dots, \mathfrak{q}_{n_{\mathrm{Sel}}+1}\}$, $Q_1$ is a local cube at every $v \mid \mathfrak{M}$ and a tame unit elsewhere, so $W_v(\rho) = W_v(A_0)$. At the $j = n_{\mathrm{Sel}} + 1$ new primes, $v_{\mathfrak{q}_i}(\rho) = 1$ changes the unit line to a ramified line while the evaluation map $\operatorname{ev} : S(A_0) \to \mathbb{F}_3^{n_{\mathrm{Sel}}+1}$ has rank $r_0 = n_{\mathrm{Sel}}$. By Lemma~\ref{lem:selmer-comp}, $\dim_{\mathbb{F}_3} S(\rho) \le n_{\mathrm{Sel}} + (n_{\mathrm{Sel}} + 1) - 2n_{\mathrm{Sel}} = 1$. Since $Q_1 \equiv 1 \pmod{\mathfrak{M}}$, both $v(\rho) = 0$ (for all $v \mid 6$) and the marked $p_*$-fibre valuations $(1, 0, \dots, 0)$ are preserved, so $[\rho] \in S(\rho)$ remains nonzero and $S(\rho) = \langle [\rho] \rangle$.
\end{proof}

\subsection{Terminal Prime Triple, Exact \texorpdfstring{$R$}{R}-Rank One, and Exact Torsion}

\begin{theorem}[Universal marked rank-one carrier]\label{thm:carrier}
There exists $B \in \mathcal{O}_F \setminus \{0\}$ such that:
\begin{enumerate}
  \item The valuations of $B$ on the completely split $p_*$-fibre of $F$ equal $(1, 0, \dots, 0)$, with $v_{\mathfrak{a}}(B) = 1$.
  \item The elliptic curve $E_B : y(y + B) = x^3$ has $R$-rank exactly $1$ over $F$, and exact torsion subgroup $E_B(F)_{\mathrm{tors}} = \{O, (0, 0), (0, -B)\} \cong \mathbb{Z}/3\mathbb{Z}$.
  \item Consequently,
  \begin{equation}\label{eq:lambda-gen}
  \Lambda := [3]E_B(F) = R P_0 \simeq R
  \end{equation}
  for a fixed infinite-order generator $P_0 \in \Lambda$, and membership $P \in \Lambda$ is defined existentially over $F$ by $\exists\,Q \in E_B(F),\ P = [3]Q$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1: Terminal prime triple.}
Starting from $\rho$ in Proposition~\ref{prop:ray-class}, define the positive rational integer
\[
  C := 54 p_* |N_{F/\mathbb{Q}}(\rho)|
     = 2 \cdot 3^3 p_* |N_{F/\mathbb{Q}}(\rho)|,
  \qquad
  \beta := C^3 \rho \in 2\mathcal{O}_F \setminus \{0\}.
\]
Every prime $v \mid 6 p_* \rho$ divides $C$. Since $v(C) \ge 3 v(3) > 2 v(3)$
for $v \mid 3$ and $v(C) \ge 1$ for $v \mid C$ with $v \nmid 3$, Hensel's
lemma gives $1 + C\mathcal{O}_v \subseteq (F_v^\times)^3$ at every $v \mid C$.

Since $p_* \equiv 1 \pmod 3$, choose a rational integer $t_* \in \mathbb{Z}$
that is a cubic nonresidue modulo $p_*$ (so $t_*$ represents a noncube in
$(\mathcal{O}_F/\mathfrak{a})^\times \cong \mathbb{F}_{p_*}^\times$), and
prescribe residues modulo $C\mathcal{O}_F$ by
\begin{gather*}
  m_1 \equiv t_*, \qquad n_1 \equiv -t_* \pmod{C\mathcal{O}_{\mathfrak{a}}}, \\
  m_1 \equiv 1, \qquad n_1 \equiv 1 \pmod{C\mathcal{O}_v}
  \qquad (v \mid C,\ v \neq \mathfrak{a}).
\end{gather*}
Because $C \mid \beta$, the linear congruence $(-n_1) + \beta m_1 \equiv l_1 \pmod C$
forces $l_1 \equiv t_* \pmod{C\mathcal{O}_{\mathfrak{a}}}$ and
$l_1 \equiv -1 \pmod{C\mathcal{O}_v}$ at all other $v \mid C$. All three
prescribed residues are units modulo $C$. Applying
Alp\"oge--Bhargava--Ho--Shnidman~\cite[Proposition~3.1]{ABHS26} over the
totally complex field $F$ with $I = \mathcal{O}_F$,
$\beta \in 2\mathcal{O}_F \setminus \{0\}$, modulus $C$, and
$(p_1, p_2, p_3) = (-n_1, m_1, l_1)$ therefore yields prime elements
$m_1, n_1, l_1 \in \mathcal{O}_F$ of rational-prime norm (noting
$N_{F/\mathbb{Q}}(n_1) = (-1)^{4d} N_{F/\mathbb{Q}}(-n_1) = N_{F/\mathbb{Q}}(-n_1)$)
satisfying $l_1 = \beta m_1 - n_1$ and the prescribed congruences modulo $C$.

All three prime elements are coprime to $C$ (and hence to $\beta$). Their
principal ideals $(m_1), (n_1), (l_1)$ are pairwise distinct: multiplying
residues across the completely split $p_*$-fibre gives
$N_{F/\mathbb{Q}}(m_1) \equiv t_* \pmod{p_*}$ and
$N_{F/\mathbb{Q}}(n_1) \equiv -t_* \pmod{p_*}$. Since $p_*$ is odd and
$p_* \nmid t_*$, we have $N_{F/\mathbb{Q}}(m_1) \neq N_{F/\mathbb{Q}}(n_1)$,
and both norms are positive because $F$ is totally complex, forcing
$(m_1) \neq (n_1)$. Any equality involving $(l_1)$ together with
$l_1 = \beta m_1 - n_1$ and coprimality to $\beta$ would force $(m_1) = (n_1)$,
a contradiction.

\emph{Step 2: Selmer upper bound and exact $R$-rank one.}
At $\mathfrak{a}$ we have
$m_1 n_1 l_1 \equiv t_*(-t_*)t_* = (-t_*)^3 \pmod{C\mathcal{O}_{\mathfrak{a}}}$,
and at every other $v \mid C$ we have
$m_1 n_1 l_1 \equiv (-1)^3 \pmod{C\mathcal{O}_v}$; hence
$m_1 n_1 l_1 \in (F_v^\times)^3$ for all $v \mid C$. Next, pair $\rho$ with
$m_1$ via the cubic Hilbert symbol $(\rho, m_1)_v$. At $\mathfrak{a}$,
$v_{\mathfrak{a}}(\rho) = 1$ and $m_1 \equiv t_*$ is a noncube unit, so
$(\rho, m_1)_{\mathfrak{a}} \neq 1$. At every other $v \mid C$,
$m_1 \equiv 1 \pmod{C\mathcal{O}_v}$ is a local cube, so $(\rho, m_1)_v = 1$,
and outside $C(m_1)$ both entries are tame units, so $(\rho, m_1)_v = 1$ there
as well. By Hilbert reciprocity, $(\rho, m_1)_{(m_1)} \neq 1$, meaning
$\operatorname{ev}_{(m_1)}([\rho]) \neq 0$.

Define
\[
  B := \rho m_1 n_1 l_1, \qquad
  P_* := (C\rho m_1 n_1,\ \rho m_1 n_1^2).
\]
Since $n_1 + l_1 = \beta m_1 = C^3 \rho m_1$, we compute
\[
  y(P_*)\bigl(y(P_*) + B\bigr)
  = (\rho m_1 n_1^2)\bigl(\rho m_1 n_1(n_1 + l_1)\bigr)
  = \rho^2 m_1^2 n_1^3 (C^3 \rho m_1) = x(P_*)^3,
\]
so $P_* \in E_B(F)$, with $y(P_*) = \rho m_1 n_1^2 \neq 0$ and
$y(P_*) + B = C^3 \rho^2 m_1^2 n_1 \neq 0$. Because $m_1 n_1 l_1$ is a unit at
every $v \mid p_*$, $B$ retains exact valuations $(1, 0, \dots, 0)$ along the
$p_*$-fibre. Passing from $\rho$ to $B$ preserves all local conditions outside
$\{(m_1), (n_1), (l_1)\}$ (by cubic scaling at $v \mid C$ and tame-unit
invariance elsewhere) and changes those $j = 3$ tame primes from unit lines to
ramified lines with $r_0 = 1$ (since $S(\rho) = \langle [\rho] \rangle$ and
$\operatorname{ev}_{(m_1)}([\rho]) \neq 0$). Lemma~\ref{lem:selmer-comp} yields
\[
  \dim_{\mathbb{F}_3} S(B) \le 1 + 3 - 2 = 2.
\]
At $((m_1), (n_1), (l_1))$, the Kummer images
$\delta_\phi(0, -B) = [B]$ and $\delta_\phi(P_*) = [\rho m_1 n_1^2]$ have
valuation vectors $(1, 1, 1)$ and $(1, 2, 0)$ modulo~$3$, which are
$\mathbb{F}_3$-linearly independent. Thus
$\dim_{\mathbb{F}_3}(E_B(F)/\phi E_B(F)) = \dim_{\mathbb{F}_3} S(B) = 2$.

Set $M := E_B(F)/E_B(F)_{\mathrm{tors}}$. By the Mordell--Weil theorem, $M$ is
a finitely generated $R$-module, and it is torsion-free over $R$: if a nonzero
$\lambda \in R$ annihilated the class of $P \in E_B(F)$, then
$[N_{k/\mathbb{Q}}(\lambda)]P = [\bar{\lambda}][\lambda]P$ would be torsion,
forcing $P \in E_B(F)_{\mathrm{tors}}$. Applying the snake lemma to
multiplication by $\phi$ on
$0 \to E_B(F)_{\mathrm{tors}} \to E_B(F) \to M \to 0$ (using $M[\phi] = 0$)
gives the exact sequence
\[
  0 \to E_B(F)_{\mathrm{tors}}/\phi E_B(F)_{\mathrm{tors}}
    \to E_B(F)/\phi E_B(F)
    \to M/\phi M \to 0.
\]
Since $E_B(F)_{\mathrm{tors}}$ is finite,
$\#(E_B(F)_{\mathrm{tors}}/\phi E_B(F)_{\mathrm{tors}}) = \#\ker\phi(F) = 3$,
so $\dim_{\mathbb{F}_3}(M/\phi M) = 2 - 1 = 1$. Because $R = \mathbb{Z}[\zeta]$
is a PID and $R/\phi R \cong \mathbb{F}_3$, we have $M \simeq R^t$ with
$t = \operatorname{rank}_R E_B(F) = 1$.

\emph{Step 3: Exact torsion at the marked place $\mathfrak{a}$.}
At $\mathfrak{a} \mid p_*$ we have $F_{\mathfrak{a}} = \mathbb{Q}_{p_*}$ and
$v_{\mathfrak{a}}(B) = 1$. Put $L := \mathbb{Q}_{p_*}(B^{1/3})$. Since
$U^3 - B$ is Eisenstein and $\mu_3 \subset \mathbb{Q}_{p_*}$, the extension
$L/\mathbb{Q}_{p_*}$ is cyclic and totally ramified of degree
$e_L = 3 < p_* - 1$ (as $p_* \ge 73$). Over $L$, the isomorphism
$\psi : E_B \xrightarrow{\sim} E_1$, $(x, y) \mapsto (B^{-2/3} x, B^{-1} y)$,
identifies $E_B$ with the good-reduction curve $E_1 : y(y + 1) = x^3$. On the
formal group $\widehat{E}_1(\mathfrak{m}_L)$, the degree-$j$ term of the formal
logarithm $\log(t) = \sum_{j \ge 1} (\omega_{1,j}/j) t^j$ ($\omega_{1,1}=1$,
$\omega_{1,j} \in \mathcal{O}_L$) has $L$-valuation at least
$j v_L(t) - 3 v_{p_*}(j)$. Because $p_*^{k_1} - 1 > 3k_1$ for all $k_1 \ge 1$,
every $j \ge 2$ satisfies $(j - 1) v_L(t) - 3 v_{p_*}(j) > 0$ whenever
$v_L(t) \ge 1$. Hence $v_L(\log(t)) = v_L(t)$ for all nonzero
$t \in \mathfrak{m}_L$, so $\widehat{E}_1(\mathfrak{m}_L)$ is torsion-free
(Silverman~\cite[Chs.~IV and~VII]{Sil09}) and reduction on
$E_1(L)_{\mathrm{tors}}$ is injective.

A generator $\gamma \in \operatorname{Gal}(L/\mathbb{Q}_{p_*})$ acts trivially
on the residue field $\mathbb{F}_{p_*}$ and satisfies
$\gamma(\psi(P)) = [\zeta^{\pm 1}]\psi(P)$ for every $P \in E_B(\mathbb{Q}_{p_*})$.
Reducing modulo $\mathfrak{m}_L$ therefore gives
$\widetilde{\psi(P)} = [\zeta^{\pm 1}]\widetilde{\psi(P)}$ for every
$P \in E_B(F)_{\mathrm{tors}}$, embedding $E_B(F)_{\mathrm{tors}}$ into
$\widetilde{E}_1(\mathbb{F}_{p_*})[\phi] = \{O, (0, 0), (0, -1)\}$. Since
$O, (0, 0), (0, -B) \in E_B(F)_{\mathrm{tors}}$ already realize these three
points, we obtain $E_B(F)_{\mathrm{tors}} = \{O, (0, 0), (0, -B)\} \cong \mathbb{Z}/3\mathbb{Z}$.
Finally, $[3]$ has kernel precisely $E_B(F)_{\mathrm{tors}}$, so
$\Lambda := [3]E_B(F) \simeq M \simeq R$, and we fix an infinite-order
generator $P_0 \in \Lambda$ (not necessarily equal to $P_*$).
\end{proof}

\begin{remark}[A certified explicit instance for $K = \mathbb{Q}$]\label{rem:explicit-rank-one}
For $K = \mathbb{Q}$ and $F = \mathbb{Q}(g, \zeta)$ with $g^2 = g + 1$
($s = 5$), the companion PARI/GP script \texttt{examples/marked\_rank\_one.gp}
verifies an explicit instance of Theorem~\ref{thm:carrier} directly by descent:
taking $r = -2 + 3g - 4\zeta + 2g\zeta$, $m = 1 + g + 2\zeta$,
$n = 2 - 2g + \zeta - 2g\zeta$, $l = rm - n$ (prime elements of norms
$241, 19, 31, 3691$), and $B = rmnl$, the curve $E_B$ has valuation pattern
$(1, 0, 0, 0)$ above $241$, $\dim_{\mathbb{F}_3} S(B) = 2$, exact
$R$-rank~$1$, and exact torsion $\mathbb{Z}/3\mathbb{Z}$.
\end{remark}

\section{Frobenius-Detecting Prime Set \texorpdfstring{$\mathcal{P}$}{P}}

To compare formal logarithms on $E_B$ and its conjugate $E^\sigma = E_{\sigma(B)}$
in \S6.2, we need primes $\ell$ at which the two curves reduce to nontrivial
cubic twists over $\mathbb{F}_\ell$ at every place above $\ell$, so that their
Frobenius endomorphisms differ by a nontrivial cube root of unity. Let
$r_B := \sigma(B)/B \in F^\times$, and recall that $T$ is the normal closure of
$F(\zeta_8)/\mathbb{Q}$ and $m = [F:\mathbb{Q}] = 4d$.

\begin{proposition}[Positive-density primes detecting every conjugate cubic twist]\label{prop:frob-primes}
There exists a set $\mathcal{P}$ of rational primes of positive natural density $(2/3)^{m/2}/[T:\mathbb{Q}]$ in the rational primes such that every $\ell \in \mathcal{P}$ splits completely in $T$ (in particular $\ell \equiv 1 \pmod{24}$) and satisfies $r_B \notin (F_{\mathfrak{P}}^\times)^3$ at \emph{every} place $\mathfrak{P}$ of $F$ above $\ell$.
\end{proposition}

\begin{proof}
Pair the $m$ embeddings $\tau : F \hookrightarrow T$ via the fixed-point-free involution $\tau \leftrightarrow \tau\sigma$. For each $\tau$, choose a place $\mathfrak{Q}_\tau$ of $T$ above $\tau(\mathfrak{a})$. Because $T/\mathbb{Q}$ is Galois and $p_*$ splits completely in $T$, $\operatorname{Gal}(T/\mathbb{Q})$ acts simply transitively on the places of $T$ above $p_*$ while orbits of $\operatorname{Gal}(T/F)$ correspond bijectively to places of $F$ above $p_*$; hence for any fixed place $\mathfrak{Q} \mid p_*$ of $T$, the map $\eta \mapsto \eta^{-1}(\mathfrak{Q})$ is a bijection from $\operatorname{Hom}_{\mathbb{Q}}(F, T)$ to the $m$ distinct places of $F$ above $p_*$, with $T_{\mathfrak{Q}} = \mathbb{Q}_{p_*}$. Since $B$ has valuations $(1, 0, \dots, 0)$ along the $p_*$-fibre of $F$ with $v_{\mathfrak{a}}(B) = 1$, it follows that
\[
v_{\mathfrak{Q}_\tau}(\eta(B)) = \begin{cases} 1 & \text{if } \eta = \tau, \\ 0 & \text{if } \eta \neq \tau. \end{cases}
\]
In particular, the $m$ classes $[\tau(B)] \in T^\times / T^{\times 3}$ are $\mathbb{F}_3$-linearly independent. Since $[\tau(r_B)] = [\tau\sigma(B)] - [\tau(B)]$ satisfies $[\tau\sigma(r_B)] = -[\tau(r_B)]$, selecting one representative $\tau$ from each of the $m/2$ pairs $\{\tau, \tau\sigma\}$ produces a valuation matrix $-I_{m/2}$ at $\{\mathfrak{Q}_\tau\}$, so $\dim_{\mathbb{F}_3} \langle [\tau(r_B)] : \tau \rangle = m/2$ in $T^\times/T^{\times 3}$.

Let $M_{r_B} := T\bigl(\sqrt[3]{\tau(r_B)} : \tau : F \hookrightarrow T\bigr)$. Because $\zeta_3 \in T$ and $\{\tau(r_B)\}$ is $\operatorname{Gal}(T/\mathbb{Q})$-stable, $M_{r_B}/\mathbb{Q}$ is Galois, with $\operatorname{Gal}(M_{r_B}/T) \cong (\mathbb{F}_3)^{m/2}$ by Kummer theory. Of its $3^{m/2}$ elements, exactly $2^{m/2}$ act nontrivially on every radical $\sqrt[3]{\tau(r_B)}$. This subset $C_{r_B} \subseteq \operatorname{Gal}(M_{r_B}/T)$ is closed under conjugation by $\operatorname{Gal}(M_{r_B}/\mathbb{Q})$ (which permutes the pairs $\{\tau, \tau\sigma\}$ up to sign and acts on $\mu_3$ by $\{\pm 1\}$, preserving nonvanishing of every coordinate). By the Chebotarev density theorem, the set $\mathcal{P}$ of rational primes $\ell$ unramified in $M_{r_B}$ with $\operatorname{Frob}_\ell \subset C_{r_B}$ has natural density $(2/3)^{m/2}/[T:\mathbb{Q}] > 0$. Every $\ell \in \mathcal{P}$ splits completely in $T$ (hence $\ell \equiv 1 \pmod{24}$, as $\zeta_8, \zeta_3 \in T$) and has $\tau(r_B) \notin (T_{\mathfrak{Q}}^\times)^3$ for every $\tau$ and every $\mathfrak{Q} \mid \ell$ in $T$, and hence $r_B \notin (F_{\mathfrak{P}}^\times)^3$ at every place $\mathfrak{P} \mid \ell$ of $F$ (fixing any $\mathfrak{Q} \mid \ell$, the maps $\tau : F_{\tau^{-1}(\mathfrak{Q})} \xrightarrow{\sim} T_{\mathfrak{Q}} = \mathbb{Q}_\ell$ sweep out all $m$ places above $\ell$).
\end{proof}

In \S4 we will omit finitely many rational primes from $\mathcal{P}$ without changing its density.

\begin{remark}[A split-prime computation over a non-Galois cubic field]
\label{rem:cubic-computation}
Let $K=\mathbb{Q}(\alpha)$ with $\alpha^3-4\alpha+1=0$. The cubic has
no rational root and has positive nonsquare discriminant $229$, so $K$
is totally real and non-Galois. Put $F=K(\sqrt{5},\zeta_3)$ and take
$B=\alpha+\sqrt{5}+\zeta_3-7$. This example checks the local marking and
the Frobenius twist used in \S6.2. The global rank assertion uses the
separate choice of $B$ in Theorem~\ref{thm:carrier}.

Both $241$ and $1249$ split completely in $T$ (hence in $F$, with
$241, 1249 \equiv 1 \pmod{24}$); since the index
$[\mathcal{O}_F : \mathbb{Z}[\alpha, \sqrt{5}, \zeta_3]] = 2^6$ is coprime
to $241$ and $1249$, the twelve places above either prime correspond directly
to the root triples $(\alpha, \sqrt{5}, \zeta_3)$ modulo that prime.
At $241$, exactly one residue triple $(\alpha,\sqrt{5},\zeta_3)$ gives
$B=0$, namely $(95,138,15)$. Its lift modulo $241^2$ is
$(3951,39421,41226)$, where $B\equiv 110\cdot 241 \pmod{241^2}$.
This gives the valuation pattern $(1,0,\dots,0)$.

At $\ell=1249$, the twelve triples are the Cartesian product
\[
 \{644,754,1100\}\times\{440,809\}\times\{93,1155\}.
\]
Each gives a noncube $r=\sigma(B)/B$ in $\mathbb{F}_\ell^\times$.
For example, the triple $(644,440,93)$ gives $B=1170$, $\sigma(B)=290$,
and $\mu=r^{2(\ell-1)/3}=93=\zeta_3$. Direct point counts give
$\#E_B(\mathbb{F}_\ell)=1236$ and $\#E_{\sigma(B)}(\mathbb{F}_\ell)=1317$.
Here $\pi=27+40\zeta_3$ has norm $1249$, trace $14$, and acts as zero on
the invariant differential over $\mathbb{F}_{1249}$ under $\zeta_3 \mapsto 93$
(since $27 + 40\cdot 93 = 3\cdot 1249 \equiv 0 \pmod{1249}$). The predicted
twisted trace is $\operatorname{Tr}(\mu\pi)=-67$, agreeing with
$1249+1-1317$. The script \texttt{examples/marked\_cubic.py} in the companion
repository verifies this agreement against independent point counts at all
twelve places above $1249$.
\end{remark}

\section{Height Tubes via Jaswal Theorems 1.6 and 10.2}

In this section we import Jaswal's odd-contact height estimates~\cite{Jas26},
pull them back along $z = 1 + Q/\xi$ to an existentially definable tube
$\operatorname{Tube}(\xi)$ governed by an even-degree polynomial $G(\xi)$, and
freeze the exceptional set $S$ and constants $(e, p_0, C_H)$ in a strictly
acyclic order prior to \S\S5--7.

Following the notation of Jaswal~\cite[\S3]{Jas26}, for any rational prime
$q \ge 7$, define
\[
  D_q := q^2 + 3, \quad
  a_q := \frac{(q - 3)(q + 1)}{D_q}, \quad
  b_q := \frac{(q - 1)(q + 3)}{D_q^2},
\]
\[
  x_q(z) := \frac{a_q z + b_q}{q z^2}, \qquad
  g_q(z) := \frac{z^4\bigl(x_q(z) - 1\bigr)\bigl(x_q(z) - 4\bigr)}{4},
\]
and (in \S\S4.1--4.3 below) use the unified tube coordinate $z := 1 + Q/\xi$.
Notice that $g_q(z) = (a_q z + b_q - qz^2)(a_q z + b_q - 4qz^2)/(4q^2)$ is a
polynomial of degree~$4$ in $z$. Together with the rational map $x_q(z)$, it
determines seven rational contact points: $\infty$ and the six pairwise distinct
finite rational contacts $\gamma \in (-1, 1)$ consisting of $0$, $-b_q/a_q$,
and the rational roots of $x_q(z) = 1$ and $x_q(z) = 4$ (whose quadratic
discriminants are $a_q^2 + 4qb_q = 1$ and
$a_q^2 + 16qb_q = ((q^2 + 6q - 3)/D_q)^2$).

In each of the two cases below, we fix Jaswal's minimal admissible finite set
$\Sigma$ of finite places of $K$ (consisting of all places above rational
primes $p \le 324$, above $Q$, and above any rational prime at which a nonzero
finite contact or the difference of two distinct finite contacts has nonzero
valuation) and import from Jaswal~\cite{Jas26} constants $H_J > 0$ and
$\kappa > 0$ together with the odd-contact height bound
\[
  h(z) \le H_J\, N_\Sigma(z)^\kappa
\]
throughout the indicated tube, where $h$ is the absolute logarithmic Weil
height and $N_\Sigma(z)$ is the product of the norms $Nw$ over all distinct
finite places $w \notin \Sigma$ of $K$ at which $z$ has positive odd contact
order with one of the seven contacts (taking the empty product to be $1$).

\subsection{Case 1: \texorpdfstring{$\sqrt{3} \notin K$}{sqrt(3) not in K}}

By Jaswal~\cite[Lemma~3.1]{Jas26}, choose a rational prime $q > 324$ with
$q \equiv 7 \pmod{12}$ and an unramified degree-one place $\mathfrak{q}$ of
$K$ above $q$. (Existence of a single unramified degree-one place holds even
when $K/\mathbb{Q}$ is non-Galois and even if $\sqrt{3}$ lies in the normal
closure of $K$.) Put $Q := q$.

Consider the two rational quaternion algebras $(-1, 3q)$ and $(-1, 11q)$.
Because $q > 324$ and $q \equiv 7 \pmod{12}$, we have $q \notin \{2, 3, 11\}$
and $3q \equiv 11q \equiv 1 \pmod 4$. Hence both algebras split at $2$ and at
$\infty$, and local Hilbert symbols show that their ramification sets over
$\mathbb{Q}$ are $\{3, q\}$ and $\{11, q\}$, respectively. After base change
to $K$, a finite place $w$ above a rational prime $p$ remains ramified if and
only if $p$ is ramified over $\mathbb{Q}$ and the local degree $[K_w : \mathbb{Q}_p]$
is odd. Consequently, the common finite ramification set of $(-1, 3q)_K$ and
$(-1, 11q)_K$ consists precisely of all places $w \mid q$ of $K$ of odd local
degree $[K_w : \mathbb{Q}_q]$, which includes the degree-one place $\mathfrak{q}$.

Impose on $\xi \in K$ the conditions:
\begin{enumerate}
  \item $1/\xi$ lies in the intersection of the valuation rings
  $\mathcal{O}_{K,w}$ over all
  $w \in \operatorname{Ram}_f((-1, 3q)_K) \cap \operatorname{Ram}_f((-1, 11q)_K)$;
  and
  \item $\xi - 2Q$ is a nonzero sum of four squares in $K$.
\end{enumerate}
Then $\xi > 2Q > 0$ at every real embedding of $K$, so $z := 1 + Q/\xi$ satisfies
$v_{\mathfrak{q}}(z - 1) = v_{\mathfrak{q}}(q/\xi) \ge 1$ and
$z \in (1, 3/2)$ at every real place, making $g_q(z)$ totally positive by
Jaswal~\cite[Lemma~3.2(b,c)]{Jas26}. Hence Jaswal~\cite[Theorem~1.6]{Jas26}
applies to every such $z$. Conversely, every rational number $\xi > 2Q$ with
$1/\xi \in \mathbb{Z}_{(q)}$ satisfies~(1) with rational witnesses (via
Daans~\cite[Theorem~5.1 and Lemma~5.2]{Daa21} over $\mathbb{Q}$) and~(2) with
rational four-square witnesses (by Lagrange after clearing a square
denominator).

\subsection{Case 2: \texorpdfstring{$\sqrt{3} \in K$}{sqrt(3) in K}}

Let $K^{\mathrm{gal}}$ be the totally real normal closure of
$K/\mathbb{Q}$. Apply Jaswal~\cite[Lemma~10.3]{Jas26} to $K^{\mathrm{gal}}$
(which is Galois, totally real, and contains $\sqrt{3}$). Because
$K^{\mathrm{gal}}/\mathbb{Q}$ is Galois, an unramified degree-one place
implies complete splitting in $K^{\mathrm{gal}}$, and hence complete splitting
in $K$. Thus both rational primes $q, q'$ supplied
by~\cite[Lemma~10.3]{Jas26} split completely in $K$, with $q \ge 7$,
$q \equiv q' \equiv 11 \pmod{12}$, $q' \nmid 6qD_q$, and $g_q(1)$ a $q'$-unit
such that $-1$ and $3g_q(1)$ are nonsquares in $\mathbb{F}_{q'}$. Since every
place $w$ of $K$ above $q$ or $q'$ is unramified of residue degree $1$
($e_w = f_w = 1$), these rational residue conditions verify
Jaswal~\cite[Definition~10.1]{Jas26} at any chosen pair of $K$-places above
$q, q'$.

Put $Q := qq'$. Over $\mathbb{Q}$, since $q \equiv q' \equiv 3 \pmod 4$ and
$q \neq q'$, the quaternion algebra $(-1, Q)$ splits at $2$ and $\infty$ and
ramifies precisely at $\{q, q'\}$. Because $q$ and $q'$ split completely in
$K$, the finite ramification set of $(-1, Q)_K$ is the union of both full
fibres $\{w \mid q\} \cup \{w \mid q'\}$.

Impose on $\xi \in K$ the conditions:
\begin{enumerate}
  \item $1/\xi$ is integral at every place
  $w \in \operatorname{Ram}_f((-1, Q)_K) = \{w \mid q\} \cup \{w \mid q'\}$;
  and
  \item $\xi - 2Q$ is a nonzero sum of four squares in $K$.
\end{enumerate}
Then $\xi > 2Q > 0$ at every real embedding of $K$ (so $z := 1 + Q/\xi$ lies
in $(1, 3/2)$ at every real place), and since $q \neq q'$ are unramified in
$K$ we have $v_w(Q) = 1$, hence $v_w(z - 1) = v_w(Q/\xi) \ge 1$ at every
$w \mid q$ and every $w \mid q'$. By Jaswal~\cite[Lemma~10.4(b)]{Jas26},
$g_q(z)$ is totally positive and $z$ lies in the two-prime positive tube, so
Jaswal~\cite[Theorem~10.2]{Jas26} (invoking~\cite[\S3.4, as modified in \S10]{Jas26})
applies to every such $z$. Conversely, every rational $\xi > 2Q$ with
$1/\xi \in \mathbb{Z}_{(q)} \cap \mathbb{Z}_{(q')}$ satisfies~(1)--(2) with
rational witnesses.

\subsection{Existential Tube Predicate, Contact Pullback, and Acyclic Constant Ordering}

By Daans~\cite[Theorem~5.1 and Lemma~5.2]{Daa21} (numbering as in
\texttt{arXiv:1812.04372v5}), for any two quaternion algebras $H_1, H_2$ over
$K$ split at every real place, the semilocal ring
\[
  T(H_1, H_2) := \bigcap_{w \in \operatorname{Ram}_f(H_1) \cap \operatorname{Ram}_f(H_2)} \mathcal{O}_{K,w}
\]
equals the sum of the reduced-trace sets of nonscalar norm-one elements of
$H_1$ and $H_2$ (taking $H_1 = H_2 = (-1, Q)_K$ in Case~2); moreover, allowing
scalar norm-one elements $\pm 1$ (whose traces $\pm 2$ lie in every
$\mathcal{O}_{K,w}$) leaves this sum unchanged, so Daans's uniform $\exists_7$
formula~\cite[Lemma~5.2]{Daa21} defines $T(H_1, H_2)$ directly. Writing
$(-1, b)_K \cong [-1/2, b)_K$ ($b \in \{3q, 11q, Q\}$) uses purely rational
parameters, so expressing $1/\xi \in T(H_1, H_2)$ via
$\exists\,\xi' \in K,\ \xi\xi' = 1 \wedge \xi' \in T(H_1, H_2)$ defines
condition~(1) existentially over $K$, and every rational $\xi$ satisfying the
corresponding $\mathbb{Q}$-condition inherits rational witnesses from the same
formula over $\mathbb{Q}$. Condition~(2) is likewise existentially definable
over $K$ with rational witnesses on rational $\xi > 2Q$ by Lagrange's
four-square theorem.

Define the eight-element rational root set and monic degree-$8$ polynomial
\[
  \Theta := \{0, -1\} \cup \left\{\frac{Q}{\gamma - 1} : \gamma \text{ finite contact}\right\},
  \qquad
  G(X) := \prod_{\theta \in \Theta} (X - \theta) \in \mathbb{Q}[X].
\]
Because every finite contact satisfies $\gamma \in (-1, 1)$, each of the six
quotients $Q/(\gamma - 1)$ satisfies $Q/(\gamma - 1) < -Q/2 \le -7/2 < -1 < 0$,
so all eight elements of $\Theta$ are pairwise distinct rationals. (Including
the extra root $-1$ makes $\deg G = 8$ even---essential for valuation parity
in \S5---while only weakly enlarging the odd-contact radical $M(\xi)$ below.)
Define $\operatorname{Tube}(\xi)$ to be the conjunction of conditions~(1)
and~(2) above (in Case~1 or Case~2 according as $\sqrt{3} \notin K$ or
$\sqrt{3} \in K$) together with $G(\xi) \neq 0$.

\begin{proposition}[Pulled-back height inequality]
\label{prop:height-pullback}
Let $S \supseteq \Sigma$ be any finite set of finite places of $K$ consisting
of full rational-prime fibres containing: all fibres supporting $Q$, all
fibres intersecting Jaswal's source exceptional set $\Sigma$, all fibres
supporting the nonzero finite contacts $\gamma$, the nonzero roots
$\theta \in \Theta$, and the pairwise differences $\theta_1 - \theta_2$
($\theta_1 \neq \theta_2 \in \Theta$), and all fibres dividing numerators or
denominators of $1 - \gamma$ for finite contacts $\gamma$. Put
\[
  c_S := \prod_{w \in S \setminus \Sigma} Nw \ge 1,
  \qquad
  C_H := H_J c_S^\kappa + \log(2Q).
\]
Then for every $\xi \in K$ satisfying $\operatorname{Tube}(\xi)$,
\begin{equation}
\label{eq:height-pullback}
  h(\xi) \le C_H\, M(\xi)^\kappa,
  \qquad
  M(\xi) := \prod_{\substack{w \notin S \\ v_w(G(\xi)) > 0 \text{ odd}}} Nw.
\end{equation}
\end{proposition}

\begin{proof}
Let $w \notin S$ be any finite place of $K$ and set $z := 1 + Q/\xi$. By our
assumptions on $S$, we have $v_w(Q) = 0$, $v_w(1 - \gamma) = 0$ and
$v_w(\gamma) \ge 0$ for every finite contact $\gamma$, $v_w(\theta) = 0$ for
every $\theta \in \Theta \setminus \{0\}$, and $v_w(\theta_1 - \theta_2) = 0$
for all distinct $\theta_1, \theta_2 \in \Theta$. We consider three cases:
\begin{itemize}
  \item If $v_w(\xi) < 0$, then $v_w(Q/\xi) > 0$, so
  $z \equiv 1 \pmod{\mathfrak{m}_w}$. Hence $v_w(1/z) = 0$ and
  $v_w(z - \gamma) = v_w(1 - \gamma) = 0$ for every finite contact $\gamma$, so
  $z$ has no positive contact at $w$ (and $v_w(G(\xi)) = 8 v_w(\xi) < 0$).
  \item If $v_w(\xi) > 0$, then $v_w(z) = -v_w(\xi) < 0$ while
  $v_w(\gamma) \ge 0$, so $v_w(z - \gamma) = -v_w(\xi) < 0$ (no finite contact
  at $w$). At $\infty$, $1/z = \xi/(\xi + Q)$ has
  $v_w(1/z) = v_w(\xi) = v_w(G(\xi))$ because every nonzero $\theta \in \Theta$
  is a $w$-unit.
  \item If $v_w(\xi) = 0$, then $v_w(z) = v_w(\xi + Q) \ge 0$, so
  $v_w(1/z) \le 0$ (no contact at $\infty$). For every finite contact $\gamma$,
  \[
    z - \gamma = \frac{(1 - \gamma)\bigl(\xi - Q/(\gamma - 1)\bigr)}{\xi}
    \quad\Longrightarrow\quad
    v_w(z - \gamma) = v_w\!\left(\xi - \frac{Q}{\gamma - 1}\right).
  \]
  Since every $\theta' \in \Theta$ is $w$-integral, we have
  $v_w(\xi - \theta') \ge 0$ for all $\theta' \in \Theta$; because distinct
  roots in $\Theta$ remain incongruent modulo $w$, at most one linear factor of
  $G(\xi)$ has positive $w$-valuation. Thus whenever $v_w(z - \gamma) > 0$, we
  have $v_w(G(\xi)) = v_w(z - \gamma)$.
\end{itemize}
In all three cases, every place $w \notin S$ contributing to $N_\Sigma(z)$ also
contributes to $M(\xi)$. Each place $w \in S \setminus \Sigma$ contributes at
most one factor of $Nw$ to $N_\Sigma(z)$, so $N_\Sigma(z) \le c_S\, M(\xi)$.
Finally, since $\xi = Q/(z - 1)$ satisfies
$h(\xi) \le h(Q) + h(z - 1) \le h(z) + \log(2Q)$ and $M(\xi) \ge 1$ (so
$M(\xi)^\kappa \ge 1$), the imported bound $h(z) \le H_J N_\Sigma(z)^\kappa$
gives
\[
  h(\xi)
  \le H_J c_S^\kappa M(\xi)^\kappa + \log(2Q)
  \le \bigl(H_J c_S^\kappa + \log(2Q)\bigr) M(\xi)^\kappa
  = C_H\, M(\xi)^\kappa,
\]
establishing~\eqref{eq:height-pullback}.
\end{proof}

\medskip\noindent\emph{Freezing the parameters $e$, $S_{\mathrm{pre}}$,
$p_0$, $S$, and $C_H$.}
With $\kappa > 0$ and $\Sigma$ already fixed by~\cite{Jas26}, we fix the
remaining global parameters in the following strictly acyclic order:
\[
  K \longrightarrow (q, Q, \Sigma, H_J, \kappa)
    \longrightarrow e
    \longrightarrow S_{\mathrm{pre}}
    \longrightarrow p_0
    \longrightarrow S
    \longrightarrow (c_S, C_H, \mathcal{P}).
\]
Specifically, set $e := \max(1, \lceil d\kappa \rceil)$, and let
$S_{\mathrm{pre}} \supseteq \Sigma$ be the union of the full rational-prime
fibres of $K$ above: all primes required by Proposition~\ref{prop:height-pullback},
the primes $2, 3, 7$, all rational primes $\le e + 1$, all rational primes
ramifying in $T/\mathbb{Q}$, and all rational primes supporting $B$ or any
conjugate of $B$. By Chebotarev's density theorem, fix one rational prime $p_0$
that splits completely in $T$ and lies outside every fibre in $S_{\mathrm{pre}}$
(so $p_0 \equiv 1 \pmod{24}$, $p_0 > e + 1$, $p_0 \nmid 42$, and $E_B, E^\sigma$
have good reduction above $p_0$). Finally, put
$S := S_{\mathrm{pre}} \cup \{w \mid p_0\}$, fix
$c_S := \prod_{w \in S \setminus \Sigma} Nw$ and
$C_H := H_J c_S^\kappa + \log(2Q)$ in~\eqref{eq:height-pullback}, and delete
the finitely many rational primes below $S$ from $\mathcal{P}$ (leaving its
positive natural density unchanged; in particular $p_0 \notin \mathcal{P}$ and
no place above $p_0$ is counted in $M(\xi)$). All subsequent constants in \S6
($C_1, M_0$) and \S7 ($C_2, t_0$) depend only on this already-frozen data and
on the fixed curve $E_B$.

\section{\'Etale-Algebra Tensor Lifts, Local Poles, and One Common Rational Shift}

\subsection{The \'Etale Algebra \texorpdfstring{$\mathcal{A} = K \otimes_{\mathbb{Q}} F$}{A = K tensor F} and Arbitrary Lifts}

To apply Green--Tao progressions in \S5.4 and Bhargava--Burungale's rational
criterion~\cite[Lemma~2.2]{BB26}, our completeness witnesses must produce
rational offsets and a rational norm $u$, even though our curve coordinates lie
in $F$ and $K \neq \mathbb{Q}$. We achieve this by lifting elements of $F$ to
the finite \'etale $K$-algebra
\[
  \mathcal{A} := K \otimes_{\mathbb{Q}} F
\]
equipped with its multiplication surjection $\pi : \mathcal{A} \to F$,
$a \otimes b \mapsto ab$. As a $K$-algebra,
$\mathcal{A} \cong F \times \prod_{i \ge 2} L_i$ (with the complementary
product empty when $K = \mathbb{Q}$) is a finite product of number fields of
total $K$-dimension $m = [F:\mathbb{Q}] = 4d$, with $F$ appearing as a
distinguished direct factor of $K$-dimension~$4$. Fixing a $\mathbb{Q}$-basis
of $F$ (which induces a $K$-basis of $\mathcal{A}$) and a $K$-basis of $F$,
multiplication in $F$ and $\mathcal{A}$, the projection $\pi$, the
$K$-automorphism $\sigma$ of $F$, the multiplication matrix
$\operatorname{mult}_X \in M_m(K)$, and the determinant norm
$N_{\mathcal{A}/K}(X) := \det(\operatorname{mult}_X) \in K$ are polynomial
maps over $K$.

By a \emph{lift} of $y \in F$ we mean an unconstrained existential variable
$Y \in \mathcal{A}$ satisfying the linear equation $\pi(Y) = y$; its
coordinates in the complementary factors $\prod_{i \ge 2} L_i$ are completely
free. Every $y \in F$ possesses the \emph{distinguished lift}
$1 \otimes y \in \mathcal{A}$. Because $\operatorname{mult}_{1 \otimes y}$ is
obtained from the $\mathbb{Q}$-multiplication matrix of $y$ on $F$ by scalar
extension $\mathbb{Q} \hookrightarrow K$, its characteristic polynomial
$\det(U - \operatorname{mult}_{1 \otimes y})$ lies in $\mathbb{Q}[U]$ and its
determinant norm $N_{\mathcal{A}/K}(1 \otimes y) = N_{F/\mathbb{Q}}(y)$ lies
in $\mathbb{Q}$.

\subsection{Mahler-Measure Height Bound for Arbitrary Lifts}

\begin{lemma}[Arbitrary-lift height bound]
\label{lem:mahler-lift}
Let $X \in \mathcal{A}$ be any lift of $x = \pi(X) \in F$, and write
$\det(U - \operatorname{mult}_X) = U^m + c_1 U^{m-1} + \cdots + c_m \in K[U]$.
Then
\begin{equation}
\label{eq:mahler-lift}
  4 h(x)
  \le h(1 : c_1 : \cdots : c_m) + \tfrac{1}{2}\log(m + 1)
  \le \sum_{j=1}^m h(c_j) + \tfrac{1}{2}\log(m + 1).
\end{equation}
\end{lemma}

\begin{proof}
Because $F$ is a direct $K$-algebra factor of $\mathcal{A}$, the
characteristic polynomial $\chi_{F/K}(x; U)$ divides
$\det(U - \operatorname{mult}_X)$ in $K[U]$. For each place $w$ of $K$, let
$|\cdot|_w$ denote the unique extension to $\overline{K_w}$ of the standard
normalized absolute value on $K_w$ (restricting to the usual absolute value on
$\mathbb{Q}$), and write $\{\beta_1, \dots, \beta_m\}$ for the multiset of
roots of $\det(U - \operatorname{mult}_X)$ in $\overline{K_w}$. Under the
decomposition $F \otimes_K K_w \cong \prod_{v \mid w} F_v$, the four roots of
$\chi_{F/K}(x; U)$ consist of $[F_v : K_w]$ conjugates of $x_v$ for each
$v \mid w$, all of absolute value $|x|_v$. Dropping the remaining $m - 4$
factors $\max(1, |\beta_\iota|_w) \ge 1$ outside the $F$-factor therefore gives
\[
  \prod_{v \mid w} \max(1, |x|_v)^{[F_v : K_w]}
  \le \prod_{\iota=1}^m \max(1, |\beta_\iota|_w).
\]
At a finite place $w$, Gauss's lemma identifies the right-hand product with
the Gauss norm $\max(1, |c_1|_w, \dots, |c_m|_w)$. At an infinite place $w$,
Landau's inequality (combining Jensen's formula, concavity of $\log$, and
Parseval's identity) bounds the Mahler measure by the Euclidean coefficient
norm:
\[
  \prod_{\iota=1}^m \max(1, |\beta_\iota|_w)
  \le \left(1 + \sum_{j=1}^m |c_j|_w^2\right)^{1/2}
  \le \sqrt{m + 1}\,\max(1, |c_1|_w, \dots, |c_m|_w).
\]
Taking logarithms and summing over all places $w$ of $K$ with weights $n_w/d$
(using $n_v = [F_v : K_w] n_w$, $[F : \mathbb{Q}] = 4d$, and
$\sum_{w \mid \infty} n_w = d$) yields
\[
  4 h(x)
  = \frac{1}{d} \sum_{v} n_v \log \max(1, |x|_v)
  \le h(1 : c_1 : \cdots : c_m) + \tfrac{1}{2}\log(m + 1).
\]
The second inequality follows by applying
$\max(1, |c_1|_w, \dots, |c_m|_w) \le \prod_{j=1}^m \max(1, |c_j|_w)$
at every place $w$.
\end{proof}

\subsection{The Gated Determinant-Norm Test \texorpdfstring{$\operatorname{Test}(\xi; (y_{ij}))$}{Test}}

For a shift $\xi \in K$, set $D := 14 G(\xi)$. Given a nonempty finite family
of nonempty finite groups $(y_{ij})_{i, j}$ of elements of $F$, define the
existential predicate $\operatorname{Test}(\xi; (y_{ij}))$ by requiring
$\operatorname{Tube}(\xi)$, quantifying arbitrary lifts $Y_{ij} \in \mathcal{A}$
with $\pi(Y_{ij}) = y_{ij}$, requiring every denominator below to be invertible
in its indicated algebra ($\mathcal{A}$ or $K$), and imposing:
\begin{equation}
\label{eq:gated-test}
\begin{gathered}
  W_i = \prod_j \frac{D}{D + Y_{ij}^2}, \qquad
  Z = \prod_i (1 - W_i), \\
  u = N_{\mathcal{A}/K}(1 - Z), \qquad
  c = \frac{2D}{(D + u^2)^2}, \\
  \Phi(c):\ \exists\,\mathsf{s}, \mathsf{t}, \mathsf{z} \in K,\quad
  (1 - c)(\mathsf{s}^4 - c^2)(\mathsf{t}^4 - c^2) = \mathsf{z}^2.
\end{gathered}
\end{equation}
Here $D$ acts in $\mathcal{A}$ via $K \hookrightarrow \mathcal{A}$
($D \mapsto D \otimes 1$). The shape of test~\eqref{eq:gated-test}---the gates
$D/(D + Y_{ij}^2)$, the product $Z$, and $c = 2D/(D + u^2)^2$---is adapted
from Bhargava--Burungale~\cite{BB26}; our change is the gated determinant norm
$u = N_{\mathcal{A}/K}(1 - Z)$ in place of $1 - N(Z)$.

\begin{proposition}[Soundness of~\eqref{eq:gated-test} for arbitrary lifts]
\label{prop:soundness-test}
Assume $\operatorname{Test}(\xi; (y_{ij}))$ holds. Then at every place
$w \notin S$ contributing to $M(\xi)$ in~\eqref{eq:height-pullback}, and at
every local component $J$ of $\mathcal{A} \otimes_K K_w$---in particular at
every place $\mathfrak{P}$ of the distinguished factor $F$ above $w$---there
exists a group $i$ (which may depend on $J$) such that $v_J(Y_{ij}) \ge 1$ for
all $j$ (in particular $v_{\mathfrak{P}}(y_{ij}) \ge 1$ for all $j$).
\end{proposition}

\begin{proof}
Let $w \notin S$ contribute to $M(\xi)$, lying over a rational prime $p$.
Because $S$ contains the fibres above $2$ and $7$, the valuation
$A_w := v_w(D) = v_w(G(\xi)) > 0$ is odd. Because $p$ is unramified in
$T \supseteq F$, both $K_w/\mathbb{Q}_p$ and every completion
$F_{\mathfrak{q}_F}/\mathbb{Q}_p$ ($\mathfrak{q}_F \mid p$) are unramified, so
each factor of
$\mathcal{A} \otimes_K K_w \cong \prod_{\mathfrak{q}_F \mid p} (K_w \otimes_{\mathbb{Q}_p} F_{\mathfrak{q}_F}) \cong \prod_J J$
is a finite unramified field extension $J/K_w$. In particular, any uniformizer
$\varpi_w$ of $K_w$ remains a uniformizer of every $J$, and $v_J(D) = A_w$ is
odd in every component $J$. (We use the standard convention
$v_J(0) = +\infty$.) For any $Y \in \mathcal{A}$ and any component $J$, if
$Y_J = 0$ then $D/(D + Y^2) = 1$, while if $Y_J \neq 0$ then $2v_J(Y)$ is even
and $A_w$ is odd, preventing cancellation and giving
\[
  v_J\!\left(\frac{D}{D + Y^2}\right)
  = \max\bigl(0,\ A_w - 2v_J(Y)\bigr) \ge 0.
\]
Consequently $W_i, 1 - W_i, Z, 1 - Z \in \mathcal{O}_J$ in every component $J$,
for every choice of free lifts $Y_{ij} \in \mathcal{A}$.

Suppose for contradiction that in some component $J_0$, every group $i$
contains an index $j$ with $v_{J_0}(Y_{ij}) \le 0$. Then
$v_{J_0}(W_i) \ge A_w - 2v_{J_0}(Y_{ij}) \ge A_w$ for each $i$, so
$1 - W_i \equiv 1 \pmod{\varpi_w^{A_w}\mathcal{O}_{J_0}}$,
$Z = \prod_i (1 - W_i) \equiv 1 \pmod{\varpi_w^{A_w}\mathcal{O}_{J_0}}$, and
$(1 - Z)_{J_0} = \varpi_w^{A_w} b_0$ for some $b_0 \in \mathcal{O}_{J_0}$. By
base change of the determinant norm,
$u = \prod_J N_{J/K_w}((1 - Z)_J)$. Since every factor $J \neq J_0$ has
integral norm and
$N_{J_0/K_w}((1 - Z)_{J_0}) \in \varpi_w^{A_w [J_0:K_w]}\mathcal{O}_{K,w}$,
we obtain $v_w(u) \ge A_w$ (allowing $v_w(u) = +\infty$ when $u = 0$).

Hence $v_w(u^2) \ge 2A_w > A_w = v_w(D)$, so $v_w(D + u^2) = A_w$ and
$v_w(c) = v_w(2D) - 2v_w(D + u^2) = -A_w < 0$ is odd. It follows that
$v_w(1 - c) = -A_w$ is odd (in particular $1 - c \neq 0$). For any
$\mathsf{s} \in K$, if $\mathsf{s} = 0$ then $v_w(\mathsf{s}^4 - c^2) = -2A_w$
is even; if $\mathsf{s} \neq 0$ then
$v_w(\mathsf{s}^4) = 4v_w(\mathsf{s}) \equiv 0 \pmod 4$ whereas
$v_w(c^2) = -2A_w \equiv 2 \pmod 4$, so $\mathsf{s}^4 - c^2 \neq 0$ has finite
even valuation $\min(4v_w(\mathsf{s}), -2A_w)$. The same holds for
$\mathsf{t}^4 - c^2$. Thus $(1 - c)(\mathsf{s}^4 - c^2)(\mathsf{t}^4 - c^2)$ is
nonzero of odd $w$-valuation, contradicting $= \mathsf{z}^2$ (including
$\mathsf{z} = 0$).
\end{proof}

\begin{remark}[Necessity of the norm order $N_{\mathcal{A}/K}(1 - Z)$ over $1 - N_{\mathcal{A}/K}(Z)$]
\label{rem:norm-order}
When $[K:\mathbb{Q}] > 1$, $\mathcal{A} = F \times \mathcal{A}'$ with
$\mathcal{A}' \neq 0$. For a one-input test on $y = 1$, the arbitrary lift
$Y = (1, 0)$ yields $W = (D/(D+1), 1)$ and $Z = (1/(D+1), 0)$.
Bhargava--Burungale's original expression $1 - N_{\mathcal{A}/K}(Z)$ would
equal $1$ (since $Z$ vanishes on $\mathcal{A}' \neq 0$) and admit rational
witnesses at a progression shift even though $v_{\mathfrak{P}}(y) = 0$
everywhere. In contrast, the gated determinant
$u = N_{\mathcal{A}/K}(1 - Z) = N_{F/K}(D/(D+1))\cdot N_{\mathcal{A}'/K}(1) = (D/(D+1))^4$
satisfies $v_w(u) = 4A_w \ge A_w$ at every odd-contact place $w \notin S$,
forcing $v_w(c) = -A_w$ and rejecting the failing input.
\end{remark}

\subsection[One Common Rational Shift and Completeness]{One Common Rational Shift via Green--Tao and Completeness via Bhargava--Burungale\texorpdfstring{~\cite[Lemma~2.2]{BB26}}{}}

\begin{proposition}[Common rational progression and completeness of~\eqref{eq:gated-test}]\label{prop:common-shift}
Let $\mathcal{H} \subset \mathbb{Q}$ be any finite set of rational offsets
containing $0$. Then there exist positive integers $D_0$ (divisible by $14Q$)
and $\delta$, together with a rational shift $\xi_0 \in \mathbb{Q}$, such that
for every $\alpha \in \mathcal{H}$:
\begin{enumerate}
  \item $\xi_0 + \alpha$ satisfies $\operatorname{Tube}(\xi_0 + \alpha)$ (with
  rational witnesses);
  \item writing $\xi_0 + \alpha - \theta = \ell_{\alpha, \theta}/(D_0 \delta)$
  for $\theta \in \Theta$, the eight numbers $\ell_{\alpha, \theta}$
  ($\theta \in \Theta$) are pairwise distinct primes in $\mathcal{P}$ strictly
  exceeding $\max(D_0, \delta)$; and
  \item \textup{(Completeness of~\eqref{eq:gated-test})} if $(y_{ij})$ is any
  nonempty finite family of nonempty finite groups in $F$ such that at each of
  the eight primes $\ell = \ell_{\alpha, \theta}$ and each $F$-place
  $\mathfrak{P} \mid \ell$ there exists a group $i$ (which may depend on
  $\mathfrak{P}$) with $v_{\mathfrak{P}}(y_{ij}) \ge 1$ for all $j$, then
  $\operatorname{Test}(\xi_0 + \alpha; (y_{ij}))$ holds using the
  distinguished lifts $Y_{ij} = 1 \otimes y_{ij}$ and rational witnesses
  $\mathsf{s}, \mathsf{t}, \mathsf{z} \in \mathbb{Q}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Choose a positive integer $D_0$ divisible by $14Q$ and by the denominators of
all elements of $\mathcal{H} \cup \Theta$. Set
\[
  H_0 := \max_{\alpha \in \mathcal{H},\, \theta \in \Theta} |D_0(\alpha - \theta)|,
  \qquad
  J_0 := H_0 + D_0(2Q + 2).
\]
Omitting the finitely many primes $\le D_0$ from $\mathcal{P}$ leaves a subset
of positive relative density in the rational primes
(Proposition~\ref{prop:frob-primes}). By Green--Tao~\cite[Theorem~1.2]{GT08},
there exist positive integers $b, \delta$ such that $b + \delta j \in \mathcal{P}$
and $b + \delta j > D_0$ for all $0 \le j \le J_0 + H_0$. Define
\[
  \xi_0 := \frac{b + \delta J_0}{D_0 \delta} \in \mathbb{Q}.
\]
For every $\alpha \in \mathcal{H}$ and every $\theta \in \Theta$, the index
$j_{\alpha, \theta} := J_0 + D_0(\alpha - \theta)$ satisfies
$D_0(2Q + 2) \le j_{\alpha, \theta} \le J_0 + H_0$, so
$\ell_{\alpha, \theta} := b + \delta j_{\alpha, \theta} \in \mathcal{P}$ is
prime, strictly exceeds both $D_0$ and $\delta$ (hence is coprime to
$D_0\delta$), and satisfies
\[
  \xi_0 + \alpha - \theta
  = \frac{\ell_{\alpha, \theta}}{D_0 \delta}
  > \frac{j_{\alpha, \theta}}{D_0}
  \ge 2Q + 2.
\]
For fixed $\alpha$, the eight primes $\ell_{\alpha, \theta}$ are pairwise
distinct because the eight roots $\theta \in \Theta$ are distinct and
$\delta > 0$. Taking $\theta = 0$ shows $\xi_0 + \alpha - 2Q > 2 > 0$ (a sum of
four rational squares by Lagrange) and
$1/(\xi_0 + \alpha) = D_0\delta/\ell_{\alpha, 0}$ has positive $p$-adic
valuation at every $p \mid Q$ (since $Q \mid D_0$ and $\ell_{\alpha, 0} > D_0$).
Since $G(\xi_0 + \alpha) > 1$, $\operatorname{Tube}(\xi_0 + \alpha)$ holds
with rational witnesses.

For part~(3), fix $\alpha \in \mathcal{H}$ and put $L_0 := D_0\delta$,
$\Pi_\alpha := \prod_{\theta \in \Theta} \ell_{\alpha, \theta}$, and
$D := 14 G(\xi_0 + \alpha) = 14 \Pi_\alpha / L_0^8 > 14$. Choose the
distinguished lifts $Y_{ij} := 1 \otimes y_{ij} \in \mathcal{A}$. Since
$D \in \mathbb{Q}$, we have $D \otimes 1 = 1 \otimes D$ and hence
$D + Y_{ij}^2 = 1 \otimes (D + y_{ij}^2)$. At any $\mathfrak{P} \mid \ell_{\alpha, \theta}$,
the prime $\ell_{\alpha, \theta} \in \mathcal{P}$ splits completely in $F$, so
$v_{\mathfrak{P}}(D) = v_{\ell_{\alpha, \theta}}(D) = 1$ is odd while
$v_{\mathfrak{P}}(y_{ij}^2)$ is even (or $+\infty$ when $y_{ij} = 0$, where
$D > 0$). Thus $D + y_{ij}^2 \neq 0$ in $F$, so $D + Y_{ij}^2$ is invertible in
$\mathcal{A}$ and we have $W_i = 1 \otimes W_{i,F}$ and $Z = 1 \otimes Z_F$ for
\[
  W_{i,F} := \prod_j \frac{D}{D + y_{ij}^2} \in F,
  \qquad
  Z_F := \prod_i (1 - W_{i,F}) \in F.
\]

Fix $\ell = \ell_{\alpha, \theta}$ and any place $\mathfrak{P} \mid \ell$ of
$F$. By hypothesis, some group $i$ has $v_{\mathfrak{P}}(y_{ij}) \ge 1$ for all
$j$; hence $v_{\mathfrak{P}}(y_{ij}^2 / D) \ge 1$ (including when $y_{ij} = 0$)
and $D/(D + y_{ij}^2) = (1 + y_{ij}^2/D)^{-1} \equiv 1 \pmod{\mathfrak{P}}$,
giving $W_{i,F} \equiv 1 \pmod{\mathfrak{P}}$ and
$1 - W_{i,F} \in \mathfrak{P}\mathcal{O}_{F,\mathfrak{P}}$. Every other factor
$1 - W_{i',F}$ is $\mathfrak{P}$-integral by odd-valuation parity. Therefore
$Z_F \in \mathfrak{P}\mathcal{O}_{F,\mathfrak{P}}$ at every
$\mathfrak{P} \mid \ell$, and since $\ell$ splits completely (hence is
unramified) in $F$, this means
$Z_F \in \ell(\mathcal{O}_F \otimes_{\mathbb{Z}} \mathbb{Z}_{(\ell)})$. By
scalar extension of the multiplication matrix,
$u = N_{\mathcal{A}/K}(1 - Z) = N_{F/\mathbb{Q}}(1 - Z_F) \in \mathbb{Q}$, and
reducing the multiplication matrix of $1 - Z_F$ on the free
$\mathbb{Z}_{(\ell)}$-module $\mathcal{O}_F \otimes_{\mathbb{Z}} \mathbb{Z}_{(\ell)}$
modulo $\ell$ yields $u \equiv 1 \pmod{\ell}$ (in particular $u \neq 0$ and
$v_\ell(u) = 0$). Moreover, $D + u^2 \ge D > 14 > 0$ is invertible in $K$.

Finally, we verify all hypotheses of Bhargava--Burungale~\cite[Lemma~2.2]{BB26}
on $c = 2D/(D + u^2)^2 \in \mathbb{Q}$:
\begin{itemize}
  \item $0 < c \le 2/D < 1/7 < 1$.
  \item At each $\ell = \ell_{\alpha, \theta}$: $v_\ell(D) = 1$ and
  $v_\ell(u) = 0$ give $v_\ell(c) = 1$.
  \item At $p = 2$: $a_2 := v_2(L_0) \ge 1$, so $v_2(D) = 1 - 8a_2$ is negative
  and odd (hence unequal to $2v_2(u)$). If $2v_2(u) > 1 - 8a_2$, then
  $v_2(D + u^2) = 1 - 8a_2$ and $v_2(c) = 8a_2 \ge 8$ (even); if
  $2v_2(u) < 1 - 8a_2$, then $2v_2(u) \le -8a_2$ and
  $v_2(c) = 2 - 8a_2 - 4v_2(u) \ge 2 + 8a_2 \ge 10$ (even). In both cases
  $v_2(c) \ge 8 \ge 3$ is even.
  \item At $p = 7$: $a_7 := v_7(L_0) \ge 1$, so $v_7(D) = 1 - 8a_7$ is negative
  and odd. If $2v_7(u) > 1 - 8a_7$, then $v_7(c) = 8a_7 - 1 \ge 7$ (odd); if
  $2v_7(u) < 1 - 8a_7$, then $2v_7(u) \le -8a_7$ and
  $v_7(c) = 1 - 8a_7 - 4v_7(u) \ge 1 + 8a_7 \ge 9$ (odd). In both cases
  $v_7(c) \ge 7$ is odd.
  \item At every other rational prime $p$: $v_p(D) = -8 v_p(L_0)$ is even and
  $v_p(D + u^2)$ is finite (since $D + u^2 > 0$), so
  $v_p(c) = v_p(D) - 2 v_p(D + u^2)$ is even (even if cancellation produces a
  negative valuation).
\end{itemize}
Thus $c$ has a square reduced denominator, $0 < c < 1$, $v_2(c) \ge 8 \ge 3$,
and positive squarefree part $\operatorname{sqf}(c) = 7 \Pi_\alpha \equiv 7 \pmod 8$
(since every $\ell_{\alpha, \theta} \in \mathcal{P}$ satisfies
$\ell_{\alpha, \theta} \equiv 1 \pmod{24}$). Bhargava--Burungale~\cite[Lemma~2.2]{BB26}
therefore supplies rational witnesses $\mathsf{s}, \mathsf{t}, \mathsf{z} \in \mathbb{Q} \subset K$
satisfying $\Phi(c)$.
\end{proof}

\section{Squaring and Multiplication on \texorpdfstring{$\Lambda$}{Lambda}}

\subsection{Formal Guards, Truncated Logarithms, and the Squaring Predicate \texorpdfstring{$\operatorname{Sq}(P_1, P_2)$}{Sq(P\_1, P\_2)}}

Recall $E_B : y(y + B) = x^3$ and its $\sigma$-conjugate
$E^\sigma := E_{\sigma(B)} : y(y + \sigma(B)) = x^3$, with
$\Lambda = [3]E_B(F) = R P_0 \simeq R$. Because $\Lambda$ is torsion-free, no
$P \in \Lambda \setminus \{O\}$ has $x(P) = 0$ (which occurs only at the
$3$-torsion points $(0, 0), (0, -B)$) or $2y(P) + B = 0$ ($2$-torsion); in
particular $y(P) \neq 0$. Define the formal-locus guard and canonical
Weierstrass formal parameter on $E_B$ by
\[
  \rho_E(P) := \begin{cases} 1/x(P) & (P \neq O), \\ 0 & (P = O), \end{cases}
  \qquad
  t_E(P) := \begin{cases} -x(P)/y(P) & (P \neq O), \\ 0 & (P = O), \end{cases}
\]
and analogously $\rho_{E^\sigma}, t_{E^\sigma}$ on $E^\sigma$. At every
$F$-place $\mathfrak{P} \mid w \notin S$, both $E_B$ and $E^\sigma$ have good
integral reduction ($B, \sigma(B) \in \mathcal{O}_{F,\mathfrak{P}}^\times$):
a point $P \in \Lambda$ lies in the formal subgroup
$\widehat{E}_B(\mathfrak{m}_{\mathfrak{P}})$ if and only if
$v_{\mathfrak{P}}(\rho_E(P)) > 0$ (with $v_{\mathfrak{P}}(0) = +\infty$), in
which case $v_{\mathfrak{P}}(\rho_E(P)) = 2 v_{\mathfrak{P}}(t_E(P)) \ge 2$
when $P \neq O$.

In terms of $t = -x/y$ and $s_E = -1/y$, the curve equation
$s_E = t^3 + B s_E^2$ gives $s_E(t) \in \mathbb{Z}[B][[t]]$ and the exact
invariant differential
\[
  \omega_{E_B}
  = \frac{dx}{2y + B}
  = \frac{dt}{1 - 2B s_E(t)}
  = \left(1 + \sum_{j \ge 1} \omega_j t^j\right) dt,
  \qquad \omega_j \in \mathbb{Z}[B].
\]
Integrating term-by-term gives the formal logarithm
\[
  \log_{\widehat{E}_B}(t) = t + \sum_{j \ge 2} \frac{\omega_{j-1}}{j}\,t^j.
\]
Since
$[\zeta]^*\omega_{E_B} = \zeta \omega_{E_B}$ and $\sigma|_R = \mathrm{id}_R$,
both $\log_{\widehat{E}_B}$ and $\log_{\widehat{E}^\sigma}$ are
$R$-equivariant homomorphisms on their respective formal subgroups. Let
\[
  f_e(t) := t + \sum_{j=2}^e \frac{\omega_{j-1}}{j}\,t^j \in \mathbb{Q}[B][t],
  \quad
  f_e^\sigma(t) := t + \sum_{j=2}^e \frac{\sigma(\omega_{j-1})}{j}\,t^j
  \in \mathbb{Q}[\sigma(B)][t]
\]
be their degree-$e$ truncations.

\begin{lemma}[Relative truncation bound]
\label{lem:truncation}
At any $F$-place $\mathfrak{P} \mid w \notin S$ (whose underlying rational
prime $p$ is unramified in $F$ and satisfies $p > e + 1$) and any
$t \in \mathfrak{m}_{\mathfrak{P}}$ with $v_{\mathfrak{P}}(t) = k_t \ge 1$,
both $f_e$ and $f_e^\sigma$ have $\mathfrak{P}$-integral coefficients,
$v_{\mathfrak{P}}(f_e(t)) = k_t$, the series $\log_{\widehat{E}_B}(t)$
converges in $\mathfrak{m}_{\mathfrak{P}}$, and
\[
  \log_{\widehat{E}_B}(t) = f_e(t)(1 + \varepsilon),
  \qquad v_{\mathfrak{P}}(\varepsilon) \ge e,
\]
with the identical statement for $\log_{\widehat{E}^\sigma}$ and
$f_e^\sigma$.
\end{lemma}

\begin{proof}
Since $w \notin S$, $p$ is unramified in $T \supseteq F$ (\S4.3), so
$v_{\mathfrak{P}}(p) = 1$ and $v_{\mathfrak{P}}(j) = v_p(j)$ for every
integer $j \ge 1$. Since $p > e + 1$ and $B \in \mathcal{O}_{F,\mathfrak{P}}$,
we have $\omega_{j-1}/j \in \mathcal{O}_{F,\mathfrak{P}}$ for all
$2 \le j \le e$, so
$v_{\mathfrak{P}}((\omega_{j-1}/j)\,t^j) \ge j k_t \ge k_t + 1$ and hence
$v_{\mathfrak{P}}(f_e(t)) = k_t$ (vacuously for $e = 1$, where $f_1(t) = t$).
For every tail index $j \ge e + 1$, set $a := v_p(j) \ge 0$; the $j$th term
has $\mathfrak{P}$-valuation at least $k_t + (j - 1)k_t - a$. If $a = 0$,
then $(j - 1)k_t - a \ge e$. If $a \ge 1$, then $j \ge p^a$ and
$p \ge e + 2$ imply
$(j - 1)k_t - a \ge p^a - 1 - a \ge p - 2 \ge e$
(as $a \mapsto p^a - 1 - a$ is strictly increasing for $a \ge 1$). Moreover,
$(j - 1)k_t - v_p(j) \ge j - 1 - \log_p j \to +\infty$ as $j \to \infty$, so
the tail converges in $\mathcal{O}_{F_{\mathfrak{P}}}$ and satisfies
$\log_{\widehat{E}_B}(t) - f_e(t) \in \mathfrak{m}_{\mathfrak{P}}^{k_t + e}
= f_e(t)\mathfrak{m}_{\mathfrak{P}}^e$. The same argument applies to
$E^\sigma$.
\end{proof}

\medskip\noindent\emph{Definition of the single-shift squaring test and
$\operatorname{Sq}(P_1, P_2)$.} Put $n_0 := 1$ (so $P_0 = [n_0]P_0$). For
$P_1, P_2 \in \Lambda \setminus \{O\}$ and a shift $\xi \in K$ (with
$D = 14 G(\xi)$), define $\operatorname{SqTest}(\xi; P_1, P_2)$ by
quantifying $8m$ triples $(U_{i,0}, U_{i,1}, U_{i,2}) \in \Lambda^3$
($1 \le i \le 8m$), setting $V_{i,j} := [3]P_j - U_{i,j} \in \Lambda$
($j \in \{0, 1, 2\}$), requiring $U_{i,0} \neq O$, $V_{i,0} \neq O$,
$f_e(t_E(U_{i,0})) \neq 0$, and
$f_e^\sigma(t_{E^\sigma}(\sigma V_{i,0})) \neq 0$, defining
\[
  B'_{i,j} := \frac{f_e(t_E(U_{i,j}))}{f_e(t_E(U_{i,0}))},
  \qquad
  C'_{i,j} := \frac{f_e^\sigma(t_{E^\sigma}(\sigma V_{i,j}))}{f_e^\sigma(t_{E^\sigma}(\sigma V_{i,0}))}
  \qquad (j = 1, 2)
\]
(representing each point of $E_B(F)$ as $O$ or an affine pair
$(x, y) \in F^2$ via a two-branch disjunction, encoding the group law
$V_{i,j} = [3]P_j - U_{i,j}$ and fixed scalar multiplications by standard
finite-case addition chains, and setting $t_E(O) = \rho_E(O) = 0$ and
$t_{E^\sigma}(O) = \rho_{E^\sigma}(O) = 0$ whenever $U_{i,j} = O$ or
$V_{i,j} = O$ for $j \in \{1, 2\}$), and imposing $\operatorname{Test}(\xi; (y_{ij}))$
on the $8m$ groups of $9$ inputs
\[
  \rho_E(U_{i,0}),\ \rho_E(U_{i,1}),\ \rho_E(U_{i,2}),\
  \rho_{E^\sigma}(\sigma V_{i,0}),\ \rho_{E^\sigma}(\sigma V_{i,1}),\
  \rho_{E^\sigma}(\sigma V_{i,2}),
\]
\[
  \frac{B'_{i,1} - C'_{i,1}}{D^{e-1}}, \qquad
  \frac{B'_{i,2} - C'_{i,2}}{D^{e-1}}, \qquad
  \frac{(B'_{i,1})^2 - B'_{i,2}}{D^{e-1}}.
\]

Fix the constants
\[
  C_1 := \frac{1}{4}\left(m(2C_H + \log 2) + \tfrac{1}{2}\log(m + 1)\right),
\]
and let $C_E \ge 0$ be the canonical-height comparison constant on $E_B(F)$
(Silverman~\cite[Chapter~VIII, \S9]{Sil09}) satisfying
$2\widehat{h}(P) \le h(x(P)) + C_E$ for all $P \in E_B(F) \setminus \{O\}$.
Since $P_0$ has infinite order, $\widehat{h}(P_0) > 0$; fix a positive integer
$M_0$ (noting $C_1$ and $C_E$ are completely independent of $M_0$) such that
\[
  M_0^2 \widehat{h}(P_0) > C_1 + C_E.
\]

Define the existential squaring predicate $\operatorname{Sq}(P_1, P_2)$ on
$\Lambda \times \Lambda$ as the disjunction of:
\begin{itemize}
  \item \emph{Identity branch:} $(P_1, P_2) = (O, O)$; and
  \item \emph{Nonidentity branch:} $P_1, P_2 \in \Lambda \setminus \{O\}$,
  there exist arbitrary lifts $X_1, X_2 \in \mathcal{A}$ of
  $x([M_0]P_1), x([M_0]P_2) \in F$ with nonleading characteristic coefficients
  $c_{j,1}, \dots, c_{j,m} \in K$ of $\det(U - \operatorname{mult}_{X_j})$
  ($j = 1, 2$), and there exists a single shift $\xi_0 \in K$ such that
  $\operatorname{SqTest}(\xi; P_1, P_2)$ holds (with independent $8m$ triples
  per shift) at each of the $1 + 2m$ shifts
  \[
    \xi_0 \qquad\text{and}\qquad \xi_0 + c_{j,\iota}
    \qquad (j \in \{1, 2\},\ 1 \le \iota \le m).
  \]
\end{itemize}

\subsection{Soundness and Completeness of \texorpdfstring{$\operatorname{Sq}(P_1, P_2)$}{Sq(P\_1, P\_2)}}

\begin{theorem}[Existential definition of squaring on $\Lambda$]
\label{thm:squaring}
For all $P_1 = [n_1]P_0$ and $P_2 = [n_2]P_0$ in $\Lambda$ ($n_1, n_2 \in R$),
\[
  \operatorname{Sq}(P_1, P_2) \quad\Longleftrightarrow\quad n_2 = n_1^2.
\]
\end{theorem}

\begin{proof}[Proof (Soundness)]
If $(P_1, P_2) = (O, O)$, then $n_1 = n_2 = 0$ and $n_2 = n_1^2$; if exactly
one of $P_1, P_2$ equals $O$, then neither branch of $\operatorname{Sq}(P_1, P_2)$
holds, matching $n_2 \neq n_1^2$. Assume therefore that the nonidentity branch
holds with $n_1, n_2 \in R \setminus \{0\}$, and set
$\Delta := n_1^2 - n_2 \in R$. Suppose for contradiction that $\Delta \neq 0$.

Fix any one of the $1 + 2m$ shifts
$\xi \in \{\xi_0\} \cup \{\xi_0 + c_{j,\iota}\}$, and let $w \notin S$ be any
place contributing to $M(\xi)$ in~\eqref{eq:height-pullback}, with
$v_w(D) \ge 1$ odd. By Proposition~\ref{prop:soundness-test}, for every
$F$-place $\mathfrak{P} \mid w$ there is a passing group $i$ whose $9$ inputs
all have positive $\mathfrak{P}$-valuation. Dropping the group index $i$, the
six guard conditions place all six points
$U_j \in \widehat{E}_B(\mathfrak{m}_{\mathfrak{P}})$ and
$\sigma V_j \in \widehat{E}^\sigma(\mathfrak{m}_{\mathfrak{P}})$
($j = 0, 1, 2$), with $U_0, V_0 \neq O$. Write $U_j = [a_j]P_0$ and
$V_j = [b_j]P_0$ with $a_j, b_j \in R$ satisfying $a_j + b_j = 3n_j$
($a_0, b_0 \neq 0$). Inside $\widehat{E}_B(\mathfrak{m}_{\mathfrak{P}})$ we
have $[a_0]U_j = [a_j]U_0$, so $R$-equivariance of $\log_{\widehat{E}_B}$
gives $a_0 \log_{\widehat{E}_B}(t_E(U_j)) = a_j \log_{\widehat{E}_B}(t_E(U_0))$.
For each $j \in \{1, 2\}$: if $U_j = O$, then $a_j = 0$ and $B'_j = 0$, so
$a_0 B'_j - a_j = 0$ trivially; if $U_j \neq O$, then Lemma~\ref{lem:truncation}
applied to $t_E(U_0)$ and $t_E(U_j)$ gives
$a_0 f_e(t_E(U_j))(1 + \varepsilon_j) = a_j f_e(t_E(U_0))(1 + \varepsilon_0)$
with $v_{\mathfrak{P}}(\varepsilon_0), v_{\mathfrak{P}}(\varepsilon_j) \ge e$,
so dividing by $f_e(t_E(U_0))(1 + \varepsilon_j)$ yields
$a_0 B'_j = a_j(1 + \delta_j)$ with
$\delta_j := (\varepsilon_0 - \varepsilon_j)/(1 + \varepsilon_j) \in \mathfrak{m}_{\mathfrak{P}}^e$.
Since $a_j \in R \subset \mathcal{O}_{F,\mathfrak{P}}$, in both cases
\[
  v_{\mathfrak{P}}(a_0 B'_j - a_j) \ge e \qquad (j = 1, 2),
\]
valid even when $v_{\mathfrak{P}}(a_0) > 0$ (and hence even if $B'_j$ a priori
has a pole at $\mathfrak{P}$). Identically on $E^\sigma$ (using
$\sigma|_R = \mathrm{id}_R$, and handling $V_j = O$ trivially),
$v_{\mathfrak{P}}(b_0 C'_j - b_j) \ge e$.

Because $w \notin S$ is unramified in $F$, we have
$v_{\mathfrak{P}}(D) = v_w(D) \ge 1$; positivity of the three scaled difference
inputs at $\mathfrak{P}$ therefore gives
$v_{\mathfrak{P}}(B'_j - C'_j) \ge (e - 1)v_w(D) + 1 \ge e$ and
$v_{\mathfrak{P}}((B'_1)^2 - B'_2) \ge e$. Setting $\eta_j := C'_j - B'_j$
($v_{\mathfrak{P}}(\eta_j) \ge e$) and combining the two valuations yields
\[
  3(B'_j - n_j)
  = (a_0 + b_0)B'_j - (a_j + b_j)
  = (a_0 B'_j - a_j) + (b_0 C'_j - b_j) - b_0 \eta_j,
\]
whose $\mathfrak{P}$-valuation is at least $e$ (as
$b_0 \in R \subset \mathcal{O}_{F,\mathfrak{P}}$). Since $w \notin S$ excludes
primes above $3$, dividing by $3$ gives $v_{\mathfrak{P}}(B'_j - n_j) \ge e$
($j = 1, 2$). In particular $B'_1 \in \mathcal{O}_{F,\mathfrak{P}}$, so
$(B'_1)^2 \equiv n_1^2 \pmod{\mathfrak{P}^e}$, and combining with
$(B'_1)^2 \equiv B'_2 \equiv n_2 \pmod{\mathfrak{P}^e}$ gives
$\Delta = n_1^2 - n_2 \in \mathfrak{P}^e$.

\medskip\noindent\emph{Ideal-norm descent.}
Let $\mathcal{W}(\xi)$ be the finite set of places $w \notin S$ of $K$ counted
in $M(\xi)$, and let $\mathfrak{p}_w \subset \mathcal{O}_K$ be the prime ideal
of $w$, so $M(\xi) = \prod_{w \in \mathcal{W}(\xi)} N\mathfrak{p}_w$. Since
$S$ contains every rational prime ramified in $T \supseteq F$, each
$w \in \mathcal{W}(\xi)$ is unramified in $F/K$, so
$\mathfrak{p}_w\mathcal{O}_F = \prod_{\mathfrak{P} \mid w} \mathfrak{P}$ with
pairwise distinct $\mathfrak{P}$. The preceding paragraph gives
$v_{\mathfrak{P}}(\Delta) \ge e$ for every $\mathfrak{P} \mid w$ and every
$w \in \mathcal{W}(\xi)$; as the $\mathfrak{p}_w$ are pairwise coprime,
\[
  \Bigl(\prod_{w \in \mathcal{W}(\xi)} \mathfrak{p}_w\Bigr)^{e}\mathcal{O}_F
  \;\Big|\; \Delta\,\mathcal{O}_F .
\]
Taking $N_{F/\mathbb{Q}}$, using
$N_{F/\mathbb{Q}}(\mathfrak{p}_w\mathcal{O}_F) = (N\mathfrak{p}_w)^{[F:K]}$ and
\[
  |N_{F/\mathbb{Q}}(\Delta)| = N_{k/\mathbb{Q}}(\Delta)^{[F:k]}
  = |\Delta|^{2[F:k]} = |\Delta|^{[F:\mathbb{Q}]}
\]
(where $\Delta \in R \setminus \{0\}$ and $|\cdot|$ is the complex absolute value), gives
$M(\xi)^{e[F:K]} \le |\Delta|^{[F:\mathbb{Q}]}$, i.e.\
$M(\xi)^{4e} \le |\Delta|^{4d}$. Since $e \ge d\kappa$, $M(\xi) \ge 1$ and
$|\Delta| \ge 1$, \eqref{eq:height-pullback} yields
\begin{equation}\label{eq:sq-descent}
  M(\xi)^{e} \le |\Delta|^{d}, \qquad
  h(\xi) \le C_H\, M(\xi)^{\kappa} \le C_H\, |\Delta| .
\end{equation}
Notice that this ideal-norm descent uses no assumption on the splitting
behavior in $k$ of the rational primes below $\mathcal{W}(\xi)$.

Applying~\eqref{eq:sq-descent} at $\xi_0$ and at each $\xi_0 + c_{j,\iota}$,
subtraction gives
$h(c_{j,\iota}) \le h(\xi_0 + c_{j,\iota}) + h(\xi_0) + \log 2 \le (2C_H + \log 2)|\Delta|$
(since $|\Delta| \ge 1$). Lemma~\ref{lem:mahler-lift} then yields, for
$j \in \{1, 2\}$,
\[
  h\bigl(x([M_0]P_j)\bigr)
  \le \frac{1}{4}\left(\sum_{\iota=1}^m h(c_{j,\iota}) + \tfrac{1}{2}\log(m + 1)\right)
  \le C_1 |\Delta|.
\]
Because $h(x([\zeta]P)) = h(\zeta x(P)) = h(x(P))$ gives
$\widehat{h}([\zeta]P) = \widehat{h}(P)$ and $P + [\zeta]P = -[\zeta^2]P$
gives $\langle P, [\zeta]P \rangle = -\widehat{h}(P)$, the quadratic form
$\widehat{h}$ satisfies $\widehat{h}([\lambda]P) = |\lambda|^2 \widehat{h}(P)$
for all $\lambda \in R$, hence
$\widehat{h}([M_0]P_j) = M_0^2 |n_j|^2 \widehat{h}(P_0)$.
Summing $2\widehat{h}([M_0]P_j) \le h(x([M_0]P_j)) + C_E$ over $j = 1, 2$ and
setting $S_1 := |n_1|^2 + |n_2|^2 \ge 1$ gives
\[
  2 M_0^2 \widehat{h}(P_0) S_1 \le 2 C_1 |\Delta| + 2 C_E.
\]
Since $n_2 \in R \setminus \{0\}$ satisfies $|n_2| \ge 1$, we have
$|\Delta| = |n_1^2 - n_2| \le |n_1|^2 + |n_2| \le |n_1|^2 + |n_2|^2 = S_1$,
hence $2 M_0^2 \widehat{h}(P_0) S_1 \le (2C_1 + 2C_E) S_1$, contradicting the
choice $M_0^2 \widehat{h}(P_0) > C_1 + C_E$. Therefore $\Delta = 0$.
\end{proof}

\begin{proof}[Proof (Completeness)]
If $n_1 = n_2 = 0$, the identity branch $(O, O)$ holds. Suppose $n_1 \neq 0$
and $n_2 = n_1^2 \neq 0$. Choose the distinguished lifts
$X_j := 1 \otimes x([M_0]P_j) \in \mathcal{A}$ ($j = 1, 2$); their
characteristic coefficients $c_{j,\iota}$ are rational. Apply
Proposition~\ref{prop:common-shift} to the finite rational offset set
$\mathcal{H} := \{0\} \cup \{c_{j,\iota} : j \in \{1, 2\},\ 1 \le \iota \le m\}$
to obtain a single rational shift $\xi_0 \in \mathbb{Q}$.

Fix any shift $\xi = \xi_0 + \alpha$ ($\alpha \in \mathcal{H}$). Its eight
numerator primes $\ell_{\alpha, \theta} \in \mathcal{P}$ split completely in
$T \supseteq F$ (and lie outside $S$ by \S4.3), giving exactly $8m$ pairs
$(\ell, \mathfrak{P})$ with $\ell \in \{\ell_{\alpha, \theta}\}$ and
$\mathfrak{P} \mid \ell$ a place of $F$. Assign one of the $8m$ groups to each
pair $(\ell, \mathfrak{P})$.

Fix one pair $(\ell, \mathfrak{P})$. Since $\ell \in \mathcal{P}$, we have
$\ell \equiv 1 \pmod{24}$, $F_{\mathfrak{P}} = \mathbb{Q}_\ell$, and
$\bar{r}_B = \overline{\sigma(B)/B} \in \mathbb{F}_\ell^\times \setminus (\mathbb{F}_\ell^\times)^3$.
Because $\ell \equiv 1 \pmod 3$, both $\widetilde{E}_B$ and $\widetilde{E}^\sigma$
have good ordinary reduction over $\mathbb{F}_\ell$, so the endomorphism ring
of $\widetilde{E}_B$ is an order in $\mathbb{Q}(\zeta)$ containing the maximal
order $R = \mathbb{Z}[\zeta]$, hence equals $R$ (with
$[\zeta](x, y) = (\bar{\zeta} x, y)$). Let $\pi_\ell \in R$ be the
$\mathbb{F}_\ell$-Frobenius endomorphism of $\widetilde{E}_B$ (so
$|\pi_\ell|^2 = \ell$). Choose $\eta \in \overline{\mathbb{F}_\ell}$ with
$\eta^3 = \bar{r}_B$, and let $\mu \in \mu_3(R) \setminus \{1\}$ be the unique
lift of
$\eta^{2(\ell - 1)} = (\bar{r}_B^{(\ell - 1)/3})^2 \in \mu_3(\mathbb{F}_\ell) \setminus \{1\}$
under the reduction isomorphism $\mu_3(R) \xrightarrow{\sim} \mu_3(\mathbb{F}_\ell)$
(valid since $\ell \nmid 3$). The twist isomorphism
$\widetilde{\psi} : \widetilde{E}_B \to \widetilde{E}^\sigma$,
$(x, y) \mapsto (\eta^2 x, \bar{r}_B y)$, commutes with the $R$-action and
satisfies
\[
  \operatorname{Frob}_\ell \circ \widetilde{\psi}
  = [\mu] \circ \widetilde{\psi} \circ \operatorname{Frob}_\ell,
\]
so the $\mathbb{F}_\ell$-Frobenius endomorphism of $\widetilde{E}^\sigma$ is
$\mu \pi_\ell \in R$. Define
\[
  a := -\mu(1 - \bar{\mu})(1 - \pi_\ell) \in R,
  \qquad
  b := (1 - \bar{\mu})(1 - \mu \pi_\ell) \in R.
\]
Because $|\pi_\ell| = \sqrt{\ell} > 1$ and $\mu \neq 1$, both $a$ and $b$ are
nonzero, and since $\mu + \bar{\mu} = -1$,
\[
  a + b
  = (1 - \bar{\mu})\bigl(-\mu + \mu\pi_\ell + 1 - \mu\pi_\ell\bigr)
  = (1 - \bar{\mu})(1 - \mu) = 3.
\]

Set $U_j := [a]P_j$ and $V_j := [b]P_j$ ($j = 0, 1, 2$). Then
$U_j + V_j = [3]P_j$ and $U_j, V_j \in \Lambda \setminus \{O\}$. Since
$1 - \pi_\ell \mid a$, $U_j$ reduces to $\widetilde{O}$ on
$\widetilde{E}_B(\mathbb{F}_\ell)$, so
$U_j \in \widehat{E}_B(\mathfrak{m}_{\mathfrak{P}})$ and
$v_{\mathfrak{P}}(\rho_E(U_j)) > 0$; since $1 - \mu\pi_\ell \mid b$,
$\sigma V_j = [b](\sigma P_j)$ reduces to $\widetilde{O}$ on
$\widetilde{E}^\sigma(\mathbb{F}_\ell)$, so
$\sigma V_j \in \widehat{E}^\sigma(\mathfrak{m}_{\mathfrak{P}})$ and
$v_{\mathfrak{P}}(\rho_{E^\sigma}(\sigma V_j)) > 0$. By
Lemma~\ref{lem:truncation},
$v_{\mathfrak{P}}(f_e(t_E(U_0))) = v_{\mathfrak{P}}(t_E(U_0)) \ge 1$ is
finite, so $f_e(t_E(U_0)) \neq 0$ in $F_{\mathfrak{P}}$ (hence in $F$), and
identically $f_e^\sigma(t_{E^\sigma}(\sigma V_0)) \neq 0$. Moreover,
$U_j = [n_j]U_0$ and $\sigma V_j = [n_j](\sigma V_0)$ give
$B'_j \equiv C'_j \equiv n_j \pmod{\mathfrak{P}^e}$ ($j = 1, 2$), whence
$B'_j - C'_j \in \mathfrak{P}^e$ and $(B'_1)^2 - B'_2 \in \mathfrak{P}^e$ (as
$n_1^2 = n_2$). Because $v_{\mathfrak{P}}(D) = v_\ell(D) = 1$, dividing by
$D^{e-1}$ leaves valuation $\ge 1$ for all three scaled differences. Thus all
$9$ inputs in this group have positive valuation at $\mathfrak{P}$, and
Proposition~\ref{prop:common-shift}(3) supplies distinguished-lift witnesses
for $\operatorname{SqTest}(\xi; P_1, P_2)$ at every shift
$\xi \in \{\xi_0\} \cup \{\xi_0 + c_{j,\iota}\}$.
\end{proof}

\subsection{Multiplication on \texorpdfstring{$R$}{R} and Existential Definition of \texorpdfstring{$\mathbb{Z} \subset R$}{Z subset R}}

By polarization, for $\lambda_1, \lambda_2, \lambda_3 \in R$ and
$P_{\lambda_i} := [\lambda_i]P_0 \in \Lambda$, we have
$\lambda_3 = \lambda_1\lambda_2$ if and only if there exist
$\mathsf{Q}_1, \mathsf{Q}_2, \mathsf{Q}_3 \in \Lambda$ satisfying
$\operatorname{Sq}(P_{\lambda_1} + P_{\lambda_2}, \mathsf{Q}_1)$,
$\operatorname{Sq}(P_{\lambda_1}, \mathsf{Q}_2)$,
$\operatorname{Sq}(P_{\lambda_2}, \mathsf{Q}_3)$, and
$[2]P_{\lambda_3} = \mathsf{Q}_1 - \mathsf{Q}_2 - \mathsf{Q}_3$ (uniqueness
follows because $\Lambda$ is torsion-free). Thus the ring $(R, +, \cdot)$ is
existentially interpreted in $K$ via $\lambda \mapsto [\lambda]P_0 \in \Lambda$.

To pass from $R = \mathbb{Z}[\zeta]$ to $\mathbb{Z} \subset R$, we follow the
classical Pell-equation strategy of Denef~\cite{Den75} (for quadratic rings)
and Denef--Lipshitz~\cite{DL78} (for quadratic extensions of totally real
fields). For completeness, we verify the Hasse unit index
$Q(\mathbb{Q}(\sqrt{2}, \sqrt{-3})) = 1$ and give a short self-contained
deduction of the existential definability of $\mathbb{Z}$ in $R$.

\begin{proposition}[Hasse unit index and Pell integrality over {$R = \mathbb{Z}[\zeta_3]$}]
\label{prop:denef-lipshitz}
Let $K_{\mathrm{DL}} := \mathbb{Q}(\sqrt{2}, \sqrt{-3})$ with maximal totally
real subfield $K_{\mathrm{DL}}^+ = \mathbb{Q}(\sqrt{2})$. Then:
\begin{enumerate}
  \item The roots of unity in $K_{\mathrm{DL}}$ are
  $\mu(K_{\mathrm{DL}}) = \mu_6 = \langle -\zeta_3 \rangle$, and the Hasse
  unit index is
  \[
    Q(K_{\mathrm{DL}})
    := \bigl[\mathcal{O}_{K_{\mathrm{DL}}}^\times : \mu_6\,\mathbb{Z}[\sqrt{2}]^\times\bigr]
    = 1.
  \]
  \item Every solution $(x_0, y_0) \in R^2$ to the Pell equation
  $x_0^2 - 2y_0^2 = 1$ lies in $\mathbb{Z}^2$.
  \item Consequently, the subring $\mathbb{Z}$ is existentially definable in
  $R = \mathbb{Z}[\zeta_3]$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) The biquadratic field $K_{\mathrm{DL}}/\mathbb{Q}$ has Galois group
$C_2 \times C_2$ and exactly three quadratic subfields:
$\mathbb{Q}(\sqrt{2})$, $\mathbb{Q}(\sqrt{-3})$, and $\mathbb{Q}(\sqrt{-6})$.
Hence $i = \sqrt{-1} \notin K_{\mathrm{DL}}$ (so $4 \nmid |\mu(K_{\mathrm{DL}})|$),
$\zeta_9 \notin K_{\mathrm{DL}}$ (since $[\mathbb{Q}(\zeta_9):\mathbb{Q}] = 6 \nmid 4$),
and no prime $p \ge 5$ satisfies $\zeta_p \in K_{\mathrm{DL}}$ (since
$\operatorname{Gal}(\mathbb{Q}(\zeta_5)/\mathbb{Q}) \cong C_4 \not\cong C_2 \times C_2$
and $[\mathbb{Q}(\zeta_p):\mathbb{Q}] = p - 1 > 4$ for $p \ge 7$). Thus
$\mu(K_{\mathrm{DL}}) = \mu_6$.

Let $\upsilon \in \mathcal{O}_{K_{\mathrm{DL}}}^\times$, and write
$\bar{\upsilon}$ for its complex conjugate (the image under the nontrivial
element of $\operatorname{Gal}(K_{\mathrm{DL}}/K_{\mathrm{DL}}^+)$). Then
$\upsilon\bar{\upsilon} \in \mathcal{O}_{K_{\mathrm{DL}}^+}^\times = \mathbb{Z}[\sqrt{2}]^\times$
is totally positive (at both real embeddings of $K_{\mathrm{DL}}^+$,
$\upsilon\bar{\upsilon} = |\upsilon|^2 > 0$). Let $\varepsilon_2 := 1 + \sqrt{2}$
be the fundamental unit of $\mathbb{Z}[\sqrt{2}]$. Since
$N_{K_{\mathrm{DL}}^+/\mathbb{Q}}(\pm \varepsilon_2^{k_1}) = (-1)^{k_1}$,
every totally positive unit of $\mathbb{Z}[\sqrt{2}]$ has sign $+1$ and even
exponent, so $\upsilon\bar{\upsilon} = \varepsilon_2^{2k_2} = \varepsilon_0^2$
with $\varepsilon_0 := \varepsilon_2^{k_2} \in \mathbb{Z}[\sqrt{2}]^\times$
($k_2 \in \mathbb{Z}$). On the other hand, since $K_{\mathrm{DL}}/\mathbb{Q}$
is an abelian CM field, complex conjugation commutes with every embedding
$\iota : K_{\mathrm{DL}} \hookrightarrow \mathbb{C}$, so
$|\iota(\upsilon/\bar{\upsilon})| = |\iota(\upsilon)| / |\overline{\iota(\upsilon)}| = 1$.
By Kronecker's theorem, $\zeta' := \upsilon/\bar{\upsilon} \in \mu(K_{\mathrm{DL}}) = \mu_6$.
Therefore
\[
  (\upsilon/\varepsilon_0)^2
  = (\upsilon/\bar{\upsilon})\cdot(\upsilon\bar{\upsilon}/\varepsilon_0^2)
  = \zeta' \in \mu_6,
\]
whence $(\upsilon/\varepsilon_0)^{12} = 1$, so
$\upsilon/\varepsilon_0 \in \mu(K_{\mathrm{DL}}) = \mu_6$. Thus
$\upsilon \in \mu_6\,\mathbb{Z}[\sqrt{2}]^\times$, proving
$Q(K_{\mathrm{DL}}) = 1$.

(2) Let $(x_0, y_0) \in R^2$ satisfy $x_0^2 - 2y_0^2 = 1$, and put
$\upsilon := x_0 + y_0\sqrt{2} \in \mathcal{O}_{K_{\mathrm{DL}}}$. Its
relative norm satisfies
$N_{K_{\mathrm{DL}}/k}(\upsilon) = (x_0 + y_0\sqrt{2})(x_0 - y_0\sqrt{2}) = x_0^2 - 2y_0^2 = 1$,
so $\upsilon \in \mathcal{O}_{K_{\mathrm{DL}}}^\times$. By~(1),
$\upsilon = \zeta''\,\varepsilon_2^{k_1}$ with $\zeta'' \in \mu_6$ and
$k_1 \in \mathbb{Z}$ (absorbing any sign into $\zeta''$). Applying
$N_{K_{\mathrm{DL}}/k}$---which fixes $\zeta'' \in k$ and sends
$\sqrt{2} \mapsto -\sqrt{2}$, so $N_{K_{\mathrm{DL}}/k}(\varepsilon_2) = -1$---gives
\[
  1 = N_{K_{\mathrm{DL}}/k}(\upsilon) = \zeta''^2 (-1)^{k_1}.
\]
Because $\zeta''^2 \in \mu_3$ has order dividing $3$ while
$(-1)^{k_1} \in \{\pm 1\}$ has order dividing $2$, we must have
$\zeta''^2 = 1$ (hence $\zeta'' = \pm 1$) and $(-1)^{k_1} = 1$ (hence
$k_1 = 2k_3$ is even, with $k_3 \in \mathbb{Z}$). Thus
$\upsilon = \pm (1 + \sqrt{2})^{2k_3} \in \mathbb{Z}[\sqrt{2}]$; comparing
coefficients in the $k$-basis $\{1, \sqrt{2}\}$ gives $x_0, y_0 \in \mathbb{Z}$.

(3) We claim that an element $z \in R$ lies in $\mathbb{Z}$ if and only if
either $z = 0$ or there exist $x, y, q, u, v, w \in R$ satisfying
\[
  x^2 - 2y^2 = 1, \quad y \neq 0, \quad y = zq, \quad
  u^2 - 2(2xyv)^2 = 1, \quad z - v = 4y^2 w
\]
(where on $\Lambda \subset E_B(F)$ over $K$, the condition $y \neq 0$ is simply
the affine non-identity condition $P_y \neq O$).
For soundness, write $z = a + b\zeta$ with $a, b \in \mathbb{Z}$ and assume
the second branch holds. By~(2), $x, y \in \mathbb{Z} \setminus \{0\}$ (so
$|y| \ge 1$ and $2xy \in \mathbb{Z} \setminus \{0\}$) and $u, 2xyv \in \mathbb{Z}$,
whence $v = (2xyv)/(2xy) \in \mathbb{Q} \cap R = \mathbb{Z}$. Since $z \mid y$
in $R$, taking norms gives
$\tfrac{3}{4}b^2 \le a^2 - ab + b^2 = N_{k/\mathbb{Q}}(z) \le y^2$, so
$|b| \le \tfrac{2}{\sqrt{3}}|y| < 4y^2$. On the other hand,
$(a - v) + b\zeta = z - v = 4y^2 w$ with $a, v, 4y^2 \in \mathbb{Z}$ and
$w \in \mathbb{Z} + \mathbb{Z}\zeta$ implies $4y^2 \mid b$ in $\mathbb{Z}$.
Hence $b = 0$ and $z = a \in \mathbb{Z}$.

For completeness, suppose $z \in \mathbb{Z} \setminus \{0\}$. Because
$3 + 2\sqrt{2}$ is a unit in the finite ring $(\mathbb{Z}/|z|\mathbb{Z})[\sqrt{2}]$,
there exists $m \ge 1$ such that $(3 + 2\sqrt{2})^m = x + y\sqrt{2}$ satisfies
$x^2 - 2y^2 = 1$, $y \in \mathbb{Z}_{>0}$, and $z \mid y$. Put
$a_2 := 2x^2 - 1 = 1 + 4y^2$ and $b_2 := 2xy$, so $a_2^2 - 2b_2^2 = 1$. Writing
$(a_2 + b_2\sqrt{2})^k = u_k + (b_2 v_k)\sqrt{2}$ ($k \in \mathbb{Z}$) gives
integers $u_k, v_k \in \mathbb{Z}$ satisfying $u_k^2 - 2(2xyv_k)^2 = 1$,
$v_0 = 0$, $v_1 = 1$, and $v_{k+1} = 2a_2 v_k - v_{k-1} \equiv 2v_k - v_{k-1} \pmod{4y^2}$.
By induction, $v_k \equiv k \pmod{4y^2}$ for all $k \in \mathbb{Z}$. Taking
$(u, v) = (u_z, v_z)$ gives $z - v \in 4y^2\mathbb{Z} \subset 4y^2 R$.
\end{proof}

Hence the ring $(\mathbb{Z}, +, \cdot)$ is existentially interpreted in $K$
with fixed $K$-parameters.

\section{Native Integer Recognition at \texorpdfstring{$p_0$}{p\_0} and Parameter Elimination}

\subsection{Numerator-Ideal Norm \texorpdfstring{$A(P')$}{A(P')} and the One-Input Height Bound}

For any $P' \in \Lambda \setminus \{O\}$, we have $\rho_E(P') = 1/x(P') \in F^\times$. Factor the fractional ideal $(\rho_E(P')) = \mathfrak{N}\mathfrak{D}^{-1}$ into coprime integral ideals $\mathfrak{N}, \mathfrak{D} \subseteq \mathcal{O}_F$, and define the positive integer
\[
A(P') := N_{F/\mathbb{Q}}(\mathfrak{N}) \in \mathbb{Z}_{\ge 1}.
\]
Using the numerator ideal rather than $|N_{F/\mathbb{Q}}(\rho_E(P'))|$ prevents cancellation between split places above a prime $\ell$ where $\rho_E(P')$ has zeros at some places and poles at others.

Consider the one-group, one-input test $\operatorname{Test}(\xi; (\rho_E(P')))$ at a shift $\xi \in K$. By Proposition~\ref{prop:soundness-test}, every place $w \notin S$ contributing to $M(\xi)$ (lying above a rational prime $\ell$) satisfies $v_{\mathfrak{P}}(\rho_E(P')) \ge 1$ at every $F$-place $\mathfrak{P} \mid w$, so $\mathfrak{P} \mid \mathfrak{N}$ and hence $\ell \mid N_{F/\mathbb{Q}}(\mathfrak{P}) \mid A(P')$. Letting $\mathcal{L}$ be the distinct rational primes below counted places of $M(\xi)$, we obtain
\[
M(\xi) \le \prod_{\ell \in \mathcal{L}} \ell^d \le A(P')^d
\]
(in fact $M(\xi)^4 \le A(P')$, since every $w \notin S$ is unramified in $F/K$). Fix $d_1 := e = \max(1, \lceil d\kappa \rceil)$ and put $H := A(P')^{d_1} \ge 1$. Then~\eqref{eq:height-pullback} yields $h(\xi) \le C_H M(\xi)^\kappa \le C_H H$. Consequently, imposing $\operatorname{Test}(\xi_0; (\rho_E(P')))$ and $\operatorname{Test}(\xi_0 + x; (\rho_E(P')))$ for the same $P' \in \Lambda \setminus \{O\}$ and a single $\xi_0 \in K$ yields
\[
h(x) = h\bigl((\xi_0 + x) - \xi_0\bigr) \le h(\xi_0 + x) + h(\xi_0) + \log 2 \le (2C_H + \log 2)H =: C_2 H.
\]

\subsection{The Native-Integer Predicate \texorpdfstring{$\operatorname{Nat}_K(x)$}{Nat\_K(x)} at \texorpdfstring{$p_0$}{p\_0}}

Recall from \S4.3 that $p_0$ splits completely in $T$ and was chosen outside
every fibre placed in $S$ before it (so $p_0 > e + 1$, $p_0 \nmid 42$, and
$E_B, E^\sigma$ have good reduction above $p_0$). Its full fibre was then
added to $S$, so $p_0 \notin \mathcal{P}$ and no place above $p_0$ is counted
in $M(\xi)$. Fix a positive integer $t_0$ satisfying
\[
  t_0 > \frac{C_2 + 2\log 2}{\log p_0}.
\]
Define the existential predicate $\operatorname{Nat}_K(x)$ for $x \in K$ by
quantifying $P', W \in \Lambda \setminus \{O\}$, $W' \in \Lambda$, signed
integers $a_{P'}, b_{P'}, n, a_W, b_W, H \in \mathbb{Z}$ (encoded as points
$Q_{a_{P'}}, Q_{b_{P'}}, Q_n, Q_{a_W}, Q_{b_W}, Q_H \in \Lambda$ satisfying
the $\mathbb{Z}$-predicate of \S6.3, linked to $P', W$ via
$P' = Q_{a_{P'}} + [\zeta]Q_{b_{P'}}$ and $W = Q_{a_W} + [\zeta]Q_{b_W}$
using the linear CM map $[\zeta](x, y) = (\zeta x, y)$), and a shift
$\xi_0 \in K$, subject to:
\begin{enumerate}
  \item \emph{Computable index relation on $\mathbb{Z}^6$ via DPRM:}
  $(a_{P'}, b_{P'}) \neq (0, 0)$, $(a_W, b_W) \neq (0, 0)$,
  $H = A(P')^{d_1}$, $\max(1, |n|) \le 2^H$, and at every $F$-place
  $\mathfrak{l} \mid p_0$, $v_{\mathfrak{l}}(x(W)) < 0$ (ensuring
  $W \in \widehat{E}_B(\mathfrak{m}_{\mathfrak{l}})$, rather than reducing
  to $(0, -B)$ where $v_{\mathfrak{l}}(t_E(W)) = v_{\mathfrak{l}}(x(W))$ can
  also be large) and $v_{\mathfrak{l}}(t_E(W)) \ge t_0 H$. Given the fixed
  field data (an integral basis of $\mathcal{O}_F$ and the prime ideals
  $\mathfrak{l} \mid p_0$) and fixed parameters
  $(B, P_0, [\zeta]P_0, p_0, d_1, t_0)$, exact arithmetic decides this
  relation on $(a_{P'}, b_{P'}, n, a_W, b_W, H) \in \mathbb{Z}^6$. By the
  DPRM theorem~\cite{DPR61,Mat70} (extended to signed integers by writing
  each coordinate as a difference of two sums of four squares in $\mathbb{Z}$),
  it is defined by a $\mathbb{Z}$-coefficient Diophantine equation over
  $\mathbb{Z}$, hence is existentially definable over $K$ via the interpreted
  ring $(\mathbb{Z}, +, \cdot)$ of \S6.3. Require also $W' = [n]W$ using the
  interpreted multiplication on $\Lambda$ of \S6.3.
  \item \emph{One-input height bound:} Impose
  $\operatorname{Test}(\xi_0; (\rho_E(P')))$ and
  $\operatorname{Test}(\xi_0 + x; (\rho_E(P')))$.
  \item \emph{Semilocal formal-multiplication integrality at $p_0$:}
  Define
  \[
    \alpha_W := \frac{t_E(W') - x\, t_E(W)}{t_E(W)^2} \in F
  \]
  (well-defined since $W \in \Lambda \setminus \{O\} \implies t_E(W) \in F^\times$,
  with the branch $W' = O$ encoded via a two-branch disjunction giving
  $t_E(O) = 0$ and $\alpha_W = -x/t_E(W)$), and require that all four
  nonleading coefficients of the characteristic polynomial
  $\chi_{F/K}(\alpha_W; U) \in K[U]$ lie in the semilocal ring
  \begin{equation}
  \label{eq:semilocal-p0}
    \mathcal{O}_{K, p_0} := \bigcap_{w \mid p_0} \mathcal{O}_{K, w}.
  \end{equation}
\end{enumerate}

\medskip\noindent\emph{Existential definability and equivalence of~\eqref{eq:semilocal-p0}.}
By Albert--Brauer--Hasse--Noether, there exist two quaternion algebras over
$K$ split at every real place whose common finite ramification set is
precisely $\{w \mid p_0\}$ (if $d = \#\{w \mid p_0\}$ is even, take one
quaternion algebra ramified precisely at $\{w \mid p_0\}$ twice; if $d$ is
odd, take two algebras ramified at $\{w \mid p_0\} \cup \{v_1\}$ and
$\{w \mid p_0\} \cup \{v_2\}$ for two distinct auxiliary finite places
$v_1 \neq v_2$ away from $p_0$). By Daans~\cite[Theorem~5.1 and Lemma~5.2]{Daa21}
(numbering as in \texttt{arXiv:1812.04372v5}), $\mathcal{O}_{K, p_0}$ is
existentially definable over $K$. Moreover, because $p_0$ splits completely in
$T \supseteq F$, we have $F \otimes_K K_w \cong K_w^4$ at each $w \mid p_0$,
so $\chi_{F/K}(\alpha_W; U) = \prod_{\mathfrak{l} \mid w} (U - (\alpha_W)_{\mathfrak{l}})$
over $K_w$; thus all four nonleading coefficients of
$\chi_{F/K}(\alpha_W; U)$ lie in $\mathcal{O}_{K, w}$ if and only if
$\alpha_W \in \mathcal{O}_{F, \mathfrak{l}}$ for every $\mathfrak{l} \mid w$.

\begin{theorem}[Native integer recognition in $K$]
\label{thm:nat-recognition}
For every $x \in K$,
\[
  \operatorname{Nat}_K(x) \quad\Longleftrightarrow\quad x \in \mathbb{Z}.
\]
\end{theorem}

\begin{proof}[Proof (Soundness, including $n = 0$)]
Assume $\operatorname{Nat}_K(x)$ holds, and let $n$ be its integer witness.
If $x=n$, the conclusion follows. For the rest of the argument suppose that
$x\ne n$, so $x-n$ has finite valuation at every finite place.
Item~(2) gives $h(x) \le C_2 H$
(\S7.1), while item~(1) gives $\max(1, |n|) \le 2^H$ and hence
$h(n) \le H\log 2$. Since $H \ge 1$,
\[
  h(x - n) \le h(x) + h(n) + \log 2 \le (C_2 + 2\log 2)H.
\]
At every $F$-place $\mathfrak{l} \mid p_0$, $E_B$ has good integral reduction
and $W \in \widehat{E}_B(\mathfrak{m}_{\mathfrak{l}})$ with
$v_{\mathfrak{l}}(t_E(W)) \ge t_0 H \ge 1$. On the integral formal group
$\mathcal{F} = \widehat{E}_B$ over $\mathcal{O}_{F,\mathfrak{l}}$,
multiplication by any signed integer $n \in \mathbb{Z}$ satisfies
(Silverman~\cite[Ch.~IV, Prop.~2.3(b) and Ch.~VII, Prop.~2.2]{Sil09})
\begin{align*}
  t_E(W') = t_E([n]W)
  &= [n]_{\mathcal{F}}\bigl(t_E(W)\bigr) \\
  &= n\,t_E(W) + t_E(W)^2 g_n\bigl(t_E(W)\bigr),
\end{align*}
for a power series $g_n \in \mathbb{Z}[B][[t]] \subseteq \mathcal{O}_{F,\mathfrak{l}}[[t]]$
(including $n = 0$, where $W' = O$, $t_E(W') = 0$, and $g_0 = 0$, and all
$n < 0$). Therefore
\[
  \alpha_W = \frac{n - x}{t_E(W)} + g_n\bigl(t_E(W)\bigr).
\]
Since $g_n(t_E(W)) = (t_E([n]W) - n\,t_E(W))/t_E(W)^2$ lies in
$F \cap \mathcal{O}_{F_{\mathfrak{l}}} = \mathcal{O}_{F,\mathfrak{l}}$
and item~(3) guarantees
$\alpha_W \in \mathcal{O}_{F,\mathfrak{l}}$, we obtain
$(n - x)/t_E(W) \in \mathcal{O}_{F,\mathfrak{l}}$, hence
$v_{\mathfrak{l}}(x - n) \ge v_{\mathfrak{l}}(t_E(W)) \ge t_0 H$ at every
$\mathfrak{l} \mid p_0$. Because $p_0$ splits completely in $F$, this gives
$v_w(x - n) \ge t_0 H$ at all $d$ degree-one places $w \mid p_0$ of $K$.
The product formula yields
\[
  t_0 H \log p_0
  = \frac{1}{d} \sum_{w \mid p_0} t_0 H \log Nw
  \le h\!\left(\frac{1}{x - n}\right)
  = h(x - n)
  \le (C_2 + 2\log 2)H,
\]
contradicting $t_0 > (C_2 + 2\log 2)/\log p_0$. Hence $x = n \in \mathbb{Z}$.
\end{proof}

\begin{proof}[Proof (Completeness, including $x = n = 0$)]
Suppose $x = n \in \mathbb{Z}$. Apply Proposition~\ref{prop:common-shift} to
the rational offset set $\mathcal{H} := \{0, n\}$ (for $n = 0$, simply
$\mathcal{H} = \{0\}$), obtaining a rational shift $\xi_0 \in \mathbb{Q}$ and
finitely many numerator primes $\ell \in \mathcal{P}$ for $\xi_0$ and
$\xi_0 + n$. Choose a positive integer $k_0$ so large that
$(p_0^{2mk_0})^{d_1} \ge \log_2 \max(1, |n|)$.

At each numerator prime $\ell$ and each $\mathfrak{P} \mid \ell$, the formal
subgroup $\widehat{E}_B(\mathfrak{m}_{\mathfrak{P}})$ is open of finite index
in the compact group $E_B(F_{\mathfrak{P}})$; likewise at each
$\mathfrak{l} \mid p_0$, the depth-$k_0$ formal subgroup
$\widehat{E}_B(\mathfrak{m}_{\mathfrak{l}}^{k_0})$ has finite index in
$E_B(F_{\mathfrak{l}})$. Intersecting the pullbacks of these finitely many
open subgroups in the infinite torsion-free group $\Lambda$ gives a
finite-index subgroup of $\Lambda$, supplying a nonzero element
$P' \in \Lambda \setminus \{O\}$ lying in
$\widehat{E}_B(\mathfrak{m}_{\mathfrak{P}})$ at every $\mathfrak{P} \mid \ell$
and in $\widehat{E}_B(\mathfrak{m}_{\mathfrak{l}}^{k_0})$ at every
$\mathfrak{l} \mid p_0$. At each of the $m$ places $\mathfrak{l} \mid p_0$,
$v_{\mathfrak{l}}(\rho_E(P')) = 2 v_{\mathfrak{l}}(t_E(P')) \ge 2k_0$, so
$p_0^{2mk_0} \mid A(P')$ and therefore $H := A(P')^{d_1}$ satisfies
$\max(1, |n|) \le 2^H$. Taking the distinguished lift $1 \otimes \rho_E(P')$,
Proposition~\ref{prop:common-shift}(3) verifies item~(2) at both $\xi_0$ and
$\xi_0 + n$.

With $H$ now fixed, the same finite-index argument at the $m$ places
$\mathfrak{l} \mid p_0$ supplies a nonzero $W \in \Lambda \setminus \{O\}$
with $v_{\mathfrak{l}}(t_E(W)) \ge t_0 H$ (hence
$v_{\mathfrak{l}}(x(W)) = -2 v_{\mathfrak{l}}(t_E(W)) < 0$) at every
$\mathfrak{l} \mid p_0$. Writing $P' = [a_{P'} + b_{P'}\zeta]P_0$ and
$W = [a_W + b_W\zeta]P_0$ with
$(a_{P'}, b_{P'}), (a_W, b_W) \in \mathbb{Z}^2 \setminus \{(0, 0)\}$ and
setting $W' := [n]W$ verifies item~(1) and gives
$\alpha_W = g_n(t_E(W)) \in F \cap \mathcal{O}_{F_{\mathfrak{l}}} = \mathcal{O}_{F,\mathfrak{l}}$
at every $\mathfrak{l} \mid p_0$ (with $\alpha_W = 0$ when $n = 0$), so all
four nonleading coefficients of $\chi_{F/K}(\alpha_W; U)$ lie in
$\mathcal{O}_{K, p_0}$, verifying item~(3).
\end{proof}

\subsection{Parameter Elimination and Single Integer-Coefficient Polynomial \texorpdfstring{$D_K$}{D\_K}}

Every fixed parameter appearing in $\operatorname{Nat}_K(x)$---the
$K$-coordinates of $B$, $P_0$, $[\zeta]P_0$, the structure constants of $F$
and $\mathcal{A}$, the $K$-coefficients of the projection
$\pi : \mathcal{A} \to F$, and the quaternion-algebra parameters in Daans's
predicate---belongs to $K$ (while the DPRM polynomial of item~(1) has pure
integer coefficients). Fix a primitive element $\vartheta$ of $K/\mathbb{Q}$
with primitive irreducible minimal polynomial $M_\vartheta \in \mathbb{Z}[U]$,
and express every fixed $K$-parameter as a rational polynomial in $\vartheta$;
write $\operatorname{Nat}_K(x; \vartheta)$ for the resulting existential
formula. Replace $\vartheta$ everywhere by a single new existential variable
$\vartheta' \in K$ satisfying $M_\vartheta(\vartheta') = 0$, forming
\[
  \operatorname{Nat}_K^{\mathrm{abs}}(x) :\
  \exists\,\vartheta' \in K,\quad
  M_\vartheta(\vartheta') = 0 \ \wedge\ \operatorname{Nat}_K(x; \vartheta').
\]

\medskip\noindent\emph{Proof of equivalence for both Galois and non-Galois $K$.}
If $x \in \mathbb{Z}$, taking $\vartheta' = \vartheta$ satisfies
$\operatorname{Nat}_K^{\mathrm{abs}}(x)$ by Theorem~\ref{thm:nat-recognition}.
Conversely, suppose $\operatorname{Nat}_K^{\mathrm{abs}}(x)$ holds for some
$x \in K$ and some root $\vartheta' \in K$ of $M_\vartheta$. Because
$M_\vartheta$ is irreducible of degree $[K : \mathbb{Q}]$, we have
$[\mathbb{Q}(\vartheta') : \mathbb{Q}] = [K : \mathbb{Q}]$ and hence
$\mathbb{Q}(\vartheta') = K$, so there exists a field automorphism
$\tau \in \operatorname{Aut}(K/\mathbb{Q})$ sending $\vartheta \mapsto \vartheta'$.
Applying $\tau^{-1}$ coordinatewise to any witness tuple for
$\operatorname{Nat}_K(x; \vartheta')$ transports it to a witness tuple for
$\operatorname{Nat}_K(\tau^{-1}(x); \vartheta)$ (as all formula parameters
are rational polynomials in $\vartheta$, while the DPRM polynomial for the
$\mathbb{Z}^6$-relation has pure integer coefficients fixed by $\tau^{-1}$).
By Theorem~\ref{thm:nat-recognition}, $\tau^{-1}(x) \in \mathbb{Z}$, and
since $\tau$ fixes $\mathbb{Z}$ pointwise, $x = \tau(\tau^{-1}(x)) \in \mathbb{Z}$.

Finally, convert $\operatorname{Nat}_K^{\mathrm{abs}}(x)$ into a single
polynomial equation $D_K(x, \mathbf{y}) = 0$ with
$D_K \in \mathbb{Z}[X, Y_1, \dots, Y_r]$:
\begin{itemize}
  \item eliminate all variable (rational-function) denominators $q = N/\Delta$
  in $K$, $F$, or $\mathcal{A}$ by introducing a quotient variable $q$ with
  $q\Delta = N$ and requiring $\Delta$ to be invertible;
  \item replace every nonvanishing condition $\mathsf{u} \neq 0$ in $K$ by
  $\exists\,\mathsf{u}' \in K,\ \mathsf{u}\mathsf{u}' - 1 = 0$, every
  nonvanishing condition $\alpha \neq 0$ in $F$ (resp.\ invertibility of
  $\mathsf{U} \in \mathcal{A}$) by $\exists\,\alpha' \in F,\ \alpha\alpha' - 1 = 0$
  (resp.\ $\exists\,\mathsf{U}' \in \mathcal{A},\ \mathsf{U}\mathsf{U}' - 1 = 0$)
  in $K$-coordinates, and nonscalarity $(z_1, z_2, z_3) \neq (0, 0, 0)$ in
  Daans's quaternion algebras by $z_1^2 + z_2^2 + z_3^2 \neq 0$ (exact since
  $K$ is totally real);
  \item clear all rational-number denominators so every polynomial equation
  has integer coefficients;
  \item bottom-up, collapse each conjunctive branch
  $f_1 = 0 \wedge \dots \wedge f_N = 0$ into a single equation via the sum of
  squares $f_1^2 + \dots + f_N^2 = 0$ (exact because $K$ is totally real,
  $K \hookrightarrow \mathbb{R}$), pull disjoint fresh existential variables
  outside each finite disjunction (valid since $K \neq \emptyset$) and encode
  $F_1 = 0 \vee F_2 = 0$ by the product $F_1 F_2 = 0$ (exact because $K$ is a
  field), and finally collapse all remaining outer conjunctions by a sum of
  squares.
\end{itemize}
This completes the proof of Theorem~\ref{thm:main}.

\begin{remark}[Direct sentence-wise reduction without \S\S7.1--7.2]
\label{rem:sentence-wise}
Given any polynomial $f \in \mathbb{Z}[X_1, \dots, X_n]$, translating
$\exists\,\mathbf{x} \in \mathbb{Z}^n,\ f(\mathbf{x}) = 0$ via the interpreted
integers of \S6 produces an existential sentence $\Sigma_f(\vartheta)$ over $K$.
Replacing $\vartheta$ by
$\exists\,\vartheta' \in K,\ M_\vartheta(\vartheta') = 0 \wedge \Sigma_f(\vartheta')$
is preserved in both directions by every $\tau \in \operatorname{Aut}(K/\mathbb{Q})$
because $f$ has integer coefficients. Clearing denominators and encoding
conjunctions by sums of squares and disjunctions by products yields a
computable many-one reduction from $\mathrm{H10}(\mathbb{Z})$ to
$\mathrm{H10}(K)$ on integer-coefficient polynomials, establishing
undecidability of $\mathrm{H10}(K)$ directly from \S\S2--6 and the
undecidability of $\mathrm{H10}(\mathbb{Z})$.
\end{remark}

\end{document}